\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{placeins}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{priorgreen}{RGB}{46,132,74}
\definecolor{priorgreenfill}{RGB}{228,245,228}
\definecolor{newgreen}{RGB}{10,88,38}
\definecolor{newgreenfill}{RGB}{120,196,138}
\definecolor{opengrey}{RGB}{98,102,108}
\definecolor{opengreyfill}{RGB}{224,225,228}
\definecolor{priorred}{RGB}{190,82,88}
\definecolor{priorredfill}{RGB}{249,224,224}
\definecolor{newred}{RGB}{168,18,32}
\definecolor{newredfill}{RGB}{236,154,158}
\definecolor{accentblue}{RGB}{24,84,158}
\definecolor{accentbluefill}{RGB}{216,232,250}
\definecolor{accentamber}{RGB}{172,96,10}
\definecolor{accentamberfill}{RGB}{252,238,208}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=linkblue,
  pdftitle={Minimal Apolar Schemes Have Unbounded Regularity: Negative Answers to the Bernardi-Oneto-Taufer (2024) Questions},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newcommand{\kk}{\Bbbk}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\reg}{\operatorname{reg}}
\newcommand{\crank}{\operatorname{cr}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Ess}{\operatorname{Ess}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\one}{\mathbf{1}}

\title{\Large\bfseries Minimal Apolar Schemes Have Unbounded Regularity:\\ Negative Answers to the Bernardi--Oneto--Taufer (2024) Questions}
\author{Dave Goel}
\date{\small First version: December 7, 2026. This version (1.02): December 7, 2026.}

\begin{document}
\maketitle

\begin{abstract}
Two central questions in apolarity theory and symmetric tensor decomposition---posed by Bernardi, Oneto, and Taufer (\emph{J.\ Math.\ Pures Appl.}, 2024) and featured in Gesmundo's AGATES \emph{Geometry of Tensors} problem list (2023)---ask whether every $0$-dimensional scheme realizing the cactus rank of a homogeneous polynomial of degree $d$ must be $d$-regular, or at least satisfy a uniform regularity upper bound depending only on $d$ and independent of the number of variables.

We answer both questions in the negative, simultaneously settling Problem~4 and the first question of Problem~6 in the AGATES problem list. In fact, in every degree $d \ge 3$, minimal apolar schemes have unbounded regularity as the number of variables grows, and explicit forms admit no $d$-regular minimal apolar scheme at all, ruling out any degree-only truncation cutoff for symbolic cactus-decomposition algorithms. Explicitly, we construct a family of degree-$d$ forms whose exact cactus rank we determine and whose every minimal apolar scheme is supported on a prescribed set of collinear points with local Artinian Gorenstein components of socle degree~$2$. We contrast strict uniqueness in the smallest two-point cubic case with an explicit positive-dimensional affine moduli family once the number of collinear points exceeds~$d$. Finally, we prove exact sharpness in degree---every minimal apolar scheme of a linear or quadratic form is $(d-1)$-regular---and show that in degree~$3$ our construction genuinely requires quadratic summands of rank at least~$3$, since rank-$2$ summands admit a $3$-regular apolar scheme on four collinear points. All proofs are elementary, self-contained, and computer-free.
\end{abstract}

\begin{figure}[p]
\centering
\begin{tikzpicture}[font=\sffamily]

\node[align=center, font=\sffamily\bfseries\normalsize] at (7.35, 14.35)
  {Regularity of Minimal Apolar Schemes by Degree $d$: \textbf{BEFORE} vs.\ \textbf{AFTER}};

\node[draw=black!22, rounded corners=3.5pt, fill=black!2, inner sep=6.5pt] at (7.35, 13.15) {\begin{tikzpicture}[baseline=-0.5ex]
    \draw[priorgreen, line width=0.9pt, fill=priorgreenfill, rounded corners=1.5pt] (0, 0.20) rectangle (0.44, 0.50);
    \node[anchor=west, font=\sffamily\footnotesize] at (0.56, 0.35) {Known $d$-regular classes (prior)};

    \draw[opengrey, line width=0.9pt, dashed, fill=opengreyfill, rounded corners=1.5pt] (6.85, 0.20) rectangle (7.29, 0.50);
    \node[anchor=west, font=\sffamily\footnotesize] at (7.41, 0.35) {Open (?)};

    \draw[newgreen, line width=1.15pt, fill=newgreenfill, rounded corners=1.5pt] (0, -0.34) rectangle (0.44, -0.04);
    \node[anchor=west, font=\sffamily\footnotesize\bfseries] at (0.56, -0.19) {Sharp boundary $d \le 2$ (Thm.~\ref{thm:d2})};

    \draw[newred, line width=1.15pt, fill=newredfill, postaction={pattern=north east lines, pattern color=newred!45}, rounded corners=1.5pt] (6.85, -0.34) rectangle (7.29, -0.04);
    \node[anchor=west, font=\sffamily\footnotesize\bfseries] at (7.41, -0.19) {Disproved: $\sup \reg = \infty$ (Thm.~\ref{thm:main}, NEW)};
  \end{tikzpicture}
};

\node[font=\sffamily\bfseries\small, text=black!85] at (3.20, 11.75)
  {(A)\; BEFORE (Literature through 2026)};

\begin{axis}[
  at={(0.20cm, 1.05cm)},
  width=6.95cm,
  height=11.0cm,
  xmin=0.5, xmax=6.5,
  ymin=-0.45, ymax=11.75,
  xtick={1,2,3,4,5,6},
  ytick={0,1,2,3,4,5,6,7,8,9,10},
  yticklabels={0,1,2,3,4,5,6,7,8,9,$\infty$},
  xlabel={Form degree $d$},
  ylabel={Minimal apolar regularity $\reg(W)$},
  label style={font=\sffamily\footnotesize},
  tick label style={font=\sffamily\scriptsize},
  axis lines=left,
  clip=true,
  grid=major,
  grid style={black!8}
]
  \addplot[draw=none, fill=opengreyfill, fill opacity=0.78]
    coordinates {(2.5,2.5) (6.5,6.5) (6.5,11.75) (2.5,11.75)} -- cycle;

  \addplot[draw=none, fill=priorgreenfill, fill opacity=0.85]
    coordinates {(2.5,-0.45) (6.5,-0.45) (6.5,6.5) (2.5,2.5)} -- cycle;

  \addplot[draw=none, fill=priorgreenfill, fill opacity=0.78]
    coordinates {(0.5,-0.45) (2.5,-0.45) (2.5,2.5) (0.5,0.5)} -- cycle;

  \addplot[thick, dashed, black!75, domain=0.5:6.5] {x};

  \addplot[thick, densely dotted, opengrey, domain=2.65:6.4] {0.82*x + 2.95};

  \addplot[only marks, mark=*, mark size=3.0pt, color=priorgreen]
    coordinates {(1,0) (2,1)};

  \draw[black!35, densely dashed, line width=0.7pt] (axis cs:2.5,-0.45) -- (axis cs:2.5,11.75);

  \node[font=\sffamily\bfseries\large, text=opengrey] at (axis cs:4.50, 10.65) {? \; OPEN};
  \node[font=\sffamily\scriptsize, text=opengrey, align=center, fill=opengreyfill, fill opacity=0.90, text opacity=1, rounded corners=2pt, inner sep=2pt]
    at (axis cs:4.55, 9.25) {BOT Q1 ($\reg \le d$?)\\ \& Q2 ($\reg \le R(d)$?)};
  \node[font=\sffamily\scriptsize, text=opengrey, fill=opengreyfill, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rotate=24]
    at (axis cs:4.75, 6.88) {hypothetical $R(d)$?};
  \node[font=\sffamily\scriptsize\bfseries, text=black!75, rotate=38] at (axis cs:4.55, 4.95) {$\reg(W) = d$};
  \node[font=\sffamily\fontsize{6.4}{7.8}\selectfont, text=priorgreen!85!black, align=center] at (axis cs:4.55, 1.55)
    {Prior $d$-regular:\\ $2$-jets \cite[Prop.~5.9]{BOT24}\\ $\len \le 2d{+}1$ \cite[Prop.~5.12]{BOT24}};
  \node[font=\sffamily\scriptsize, text=priorgreen!85!black, align=center] at (axis cs:1.55, 4.05)
    {$d \le 2$\\ (elementary)};
  \draw[-{Stealth[length=4pt]}, priorgreen!80!black] (axis cs:1.50, 3.35) -- (axis cs:1.95, 1.28);
\end{axis}

\draw[-{Stealth[length=8pt, width=6.5pt]}, line width=1.8pt, color=black!72]
  (6.55, 6.35) -- (7.65, 6.35);
\node[above=3pt, font=\sffamily\scriptsize\bfseries, text=black!65] at (7.10, 6.40) {This paper};

\node[font=\sffamily\bfseries\small, text=black!85] at (11.15, 11.75)
  {(B)\; AFTER (This Paper)};

\begin{axis}[
  at={(8.15cm, 1.05cm)},
  width=6.95cm,
  height=11.0cm,
  xmin=0.5, xmax=6.5,
  ymin=-0.45, ymax=11.75,
  xtick={1,2,3,4,5,6},
  ytick={0,1,2,3,4,5,6,7,8,9,10},
  yticklabels=\empty,
  xlabel={Form degree $d$},
  label style={font=\sffamily\footnotesize},
  tick label style={font=\sffamily\scriptsize},
  axis lines=left,
  clip=true,
  grid=major,
  grid style={black!8}
]
  \addplot[draw=none, fill=newredfill, fill opacity=0.52]
    coordinates {(2.5,2.5) (6.5,6.5) (6.5,11.75) (2.5,11.75)} -- cycle;
  \addplot[draw=none, pattern=north east lines, pattern color=newred!35]
    coordinates {(2.5,2.5) (6.5,6.5) (6.5,11.75) (2.5,11.75)} -- cycle;

  \addplot[draw=none, fill=priorgreenfill, fill opacity=0.80]
    coordinates {(2.5,-0.45) (6.5,-0.45) (6.5,6.5) (2.5,2.5)} -- cycle;

  \addplot[draw=none, fill=newgreenfill, fill opacity=0.72]
    coordinates {(0.5,-0.45) (2.5,-0.45) (2.5,2.5) (0.5,0.5)} -- cycle;

  \addplot[thick, dashed, black!75, domain=0.5:6.5] {x};

  \draw[newgreen!80!black, line width=1.25pt] (axis cs:2.5,-0.45) -- (axis cs:2.5,11.75);

  \addplot[only marks, mark=*, mark size=3.5pt, color=newgreen]
    coordinates {(1,0) (2,1)};

  \draw[-{Stealth[length=5.5pt, width=4.8pt]}, line width=1.6pt, color=newred] (axis cs:3,4) -- (axis cs:3,10.05);
  \draw[-{Stealth[length=5.5pt, width=4.8pt]}, line width=1.6pt, color=newred] (axis cs:4,5) -- (axis cs:4,10.05);
  \draw[-{Stealth[length=5.5pt, width=4.8pt]}, line width=1.6pt, color=newred] (axis cs:5,6) -- (axis cs:5,10.05);
  \draw[-{Stealth[length=5.5pt, width=4.8pt]}, line width=1.6pt, color=newred] (axis cs:6,7) -- (axis cs:6,10.05);

  \addplot[only marks, mark=square*, mark size=2.3pt, color=newred]
    coordinates {
      (3,4) (3,5) (3,6) (3,7) (3,8) (3,9)
      (4,5) (4,6) (4,7) (4,8) (4,9)
      (5,6) (5,7) (5,8) (5,9)
      (6,7) (6,8) (6,9)
    };

  \node[font=\sffamily\bfseries\scriptsize, text=newgreen!85!black, align=center, draw=newgreen!45, fill=newgreenfill!25, rounded corners=2.5pt, inner sep=3pt]
    at (axis cs:1.50, 5.55) {SHARP\\ $d \le 2$\\ $\reg \le d{-}1$\\ always\\ (Thm.~\ref{thm:d2})};
  \draw[-{Stealth[length=4.5pt]}, newgreen!85!black, line width=0.9pt] (axis cs:1.55, 3.85) -- (axis cs:1.95, 1.32);

  \node[font=\sffamily\bfseries\scriptsize, text=newred!90!black, align=center, fill=white, fill opacity=0.94, text opacity=1, rounded corners=2.5pt, inner sep=3pt]
    at (axis cs:4.50, 10.95) {Q1 \& Q2 DISPROVED\\ $\sup \reg(W) = \infty$ ($d \ge 3$)};

  \node[font=\sffamily\scriptsize, text=newred!85!black, align=center, fill=white, fill opacity=0.90, text opacity=1, rounded corners=2.5pt, inner sep=3pt]
    at (axis cs:4.75, 2.25) {$F_{k,m}^{(d)}$ ($k \ge d{+}2$):\\ every minimal $W$ has\\ $\reg(W) \ge k{-}1 > d$\\ (no cutoff $R(d)$)};
  \draw[-{Stealth[length=4pt]}, newred!85!black] (axis cs:4.15, 3.35) -- (axis cs:3.12, 4.12);
\end{axis}

\end{tikzpicture}
\caption{Visual phase diagram of minimal apolar scheme regularity across form degree $d$. \textbf{(A) Before:} prior work proved $d$-regularity only in restricted regimes (minimal tangential $2$-jets, length $\le 2d{+}1$, and linearly independent low-multiplicity generalized additive decompositions), leaving the region $\reg(W) > d$ open for every $d \ge 3$ (Bernardi--Oneto--Taufer \emph{JMPA} 2024 Questions~1--2; Gesmundo AGATES 2023 Problem~4 and the first question of Problem~6). \textbf{(B) After:} Theorem~\ref{thm:d2} certifies $d \le 2$ as the exact sharp positive boundary ($\reg(W) \le d{-}1$ always, leaving the region on and above the diagonal empty for $d \le 2$), while Theorem~\ref{thm:main} realizes arbitrarily large minimal apolar regularity $\reg(W) \ge k{-}1 \to \infty$ (attained with equality for $k \ge 3$ by our natural apolar scheme) at every integer $d \ge 3$ via $F_{k,m}^{(d)}$ ($k \ge d{+}2$, $m > k^3{+}11k^2{+}12k$), answering Questions~1 and~2 of~\cite{BOT24} (as well as Problem~4 and the first question of Problem~6 of~\cite{Ges23}) in the negative and ruling out any uniform degree cutoff $R(d)$ for symbolic cactus-decomposition algorithms.}
\label{fig:before-after}
\end{figure}

\section{Introduction}\label{sec:intro}

Let $\kk$ be an algebraically closed field of characteristic~$0$, and let $F \in \calS_d = \kk[X_0,\dots,X_n]_d$ be a homogeneous polynomial of degree~$d$ (equivalently, a symmetric tensor of order~$d$). Classical Waring decomposition expresses $F$ as a shortest sum of $d$-th powers of linear forms, corresponding via Macaulay's apolarity lemma to a reduced $0$-dimensional scheme $W \subset \PP^n$ apolar to $F$. Allowing arbitrary (possibly non-reduced) $0$-dimensional schemes $W \subset \PP^n$ yields the \emph{cactus rank} (or \emph{scheme length})
\[
  \crank(F) := \min\bigl\{\len(W) : W \subset \PP^n \text{ is } 0\text{-dimensional and } I(W) \subseteq \Ann(F)\bigr\},
\]
where $I(W)$ is the saturated homogeneous ideal of $W$ and $\Ann(F)$ is the apolar ideal of dual differential operators annihilating $F$ (see Section~\ref{sec:setup}); this is a fundamental invariant in algebraic geometry and tensor decomposition \cite{IK99,BR13,BB14,Lan12}. A $0$-dimensional apolar scheme $W$ with $\len(W) = \crank(F)$ is called a \emph{minimal apolar scheme} (or a scheme \emph{evincing the cactus rank}) of $F$.

For both structural geometry and symbolic algorithms, a basic invariant of a $0$-dimensional apolar scheme $W \subset \PP^n$ is its \emph{regularity} (following Bernardi--Oneto--Taufer \cite[Definition~2.8]{BOT24}, with $\N = \{0,1,2,\dots\}$):\footnote{In the Castelnuovo--Mumford convention for the ideal sheaf $\calI_W$, $\reg_{\mathrm{CM}}(\calI_W) = \reg(W) + 1$; every statement in this paper transfers with this $+1$ shift.}
\[
  \reg(W) := \min\bigl\{i \in \N : \HF_W(i) = \len(W)\bigr\} = \min\bigl\{i \in \N : h^1(\PP^n,\calI_W(i)) = 0\bigr\}.
\]
We say that $W$ is \emph{$d$-regular} if $\reg(W) \le d$, meaning that the Hilbert function $\HF_W$ already reaches $\len(W)$ in degree~$d$. For reduced schemes evincing the Waring rank, $d$-regularity is classical \cite{BT20}. In their systematic study of schemes evinced by \emph{generalized additive decompositions} (GADs---sums $F = \sum_r L_r^{d-k_r} G_r$ generalizing Waring sums of powers), Bernardi, Oneto, and Taufer (hereafter BOT) \cite{BOT24} proved that $d$-regularity also holds for all minimal tangential decompositions (components of length $\le 2$, \cite[Proposition~5.9]{BOT24}), for all irredundant apolar schemes of length at most $2d+1$ \cite[Proposition~5.12]{BOT24}, and for schemes evinced by low-multiplicity GADs with linearly independent supports \cite[Proposition~5.3]{BOT24}. At the same time, they constructed \emph{irredundant} (inclusion-minimal, but non-length-minimal) apolar schemes failing $d$-regularity \cite[Examples~5.8 and~5.10]{BOT24}.

Motivated directly by symbolic cactus-decomposition algorithms---specifically \cite[Algorithm~3]{BT20}, where $d$-regularity (or a degree-only bound $R(d)$) would yield an a priori degree cutoff for Hankel/catalecticant basis searches (see \cite[Remark~5.11]{BOT24})---Bernardi, Oneto, and Taufer \cite[\S6]{BOT24} posed two central open questions, the first of which also appears prominently alongside its GAD counterpart in Gesmundo's AGATES \emph{Geometry of Tensors} community problem list \cite[\S1.2, Problem~4 and the first question of Problem~6]{Ges23}:

\begin{itemize}[leftmargin=1.8em, itemsep=3pt]
  \item \textbf{Question 1 (\cite[\S6, Question~1]{BOT24}; \cite[\S1.2, Problem~4]{Ges23}):} \emph{Let $F \in \calS_d$ and let $W$ be a $0$-dimensional scheme evincing its cactus rank. Is $W$ necessarily $d$-regular?}
  \item \textbf{Question 2 (\cite[\S6, Question~2]{BOT24}):} \emph{Is there a sharp uniform upper bound $R(d)$---independent of the number of variables---on the regularity of schemes evincing the cactus rank of a degree-$d$ form?}
  \item \textbf{AGATES Problem 6, first question (\cite[\S1.2, Problem~6]{Ges23}):} \emph{For $F \in \calS_d$, let $W$ be the scheme associated to a GAD of minimal length. Is $\reg(W) \le d$?}
\end{itemize}

\subsection{Main results}

We answer both questions of~\cite{BOT24} in the negative for every degree $d \ge 3$---simultaneously settling Problem~4 and the first question of Problem~6 of~\cite{Ges23}---and prove that $d = 3$ is the exact sharp degree threshold. Figure~\ref{fig:before-after} summarizes the phase transition visually, and Table~\ref{tab:before-after} contrasts our results directly against prior literature.

To state our main theorem, fix integers $d \ge 3$, $k \ge 2$, and $m \ge 1$. Let $P = \Span_{\kk}\{X_0, X_1\}$ ($\dim P = 2$), let $U_r = \Span_{\kk}\{U_{r,1},\dots,U_{r,m}\}$ for $1 \le r \le k$, set $U = \bigoplus_{r=1}^k U_r$ ($\dim U = km$), and let $V = P \oplus U$ ($\dim V = km+2$). Choose pairwise non-proportional nonzero linear forms $L_1,\dots,L_k \in P$, set $p_r := [L_r] \in L := \PP(P) \subset \PP(V) = \PP^{km+1}$ and $S := \{p_1,\dots,p_k\} \subset L$, let $Q_r := \sum_{i=1}^m U_{r,i}^2 \in \Sym^2(U_r)$, and define the explicit degree-$d$ form
\begin{equation}\label{eq:Fkm}
  F_{k,m}^{(d)} := \sum_{r=1}^k L_r(X_0, X_1)^{d-2} Q_r = \sum_{r=1}^k L_r(X_0, X_1)^{d-2} \sum_{i=1}^m U_{r,i}^2 \in \Sym^d(V).
\end{equation}

\begin{theorem}[Complete Negative Resolution, Exact Cactus Rank, and Classification for All $d \ge 3$]\label{thm:main}
Let $d \ge 3$, $k \ge 2$, and $m > k^3 + 11k^2 + 12k$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=3pt]
  \item \textbf{Exact cactus rank:} $\crank\bigl(F_{k,m}^{(d)}\bigr) = k(m+2)$.
  \item \textbf{Exact support and local Gorenstein classification:} Every minimal $0$-dimensional apolar scheme $W \subset \PP^{km+1}$ of $F_{k,m}^{(d)}$ satisfies $\Supp(W) = S = \{p_1,\dots,p_k\}$ and decomposes as $W = \bigsqcup_{r=1}^k W_{p_r}$, where each $W_{p_r}$ is a local Artinian Gorenstein scheme supported at $p_r$ of exact length $m+2$ and local Artinian Hilbert function $\bigl(\dim(\frakm_{p_r}^t/\frakm_{p_r}^{t+1})\bigr)_{t \ge 0} = (1,m,1)$.
  \item \textbf{Universal regularity obstruction:} Every minimal apolar scheme $W$ of $F_{k,m}^{(d)}$ satisfies
  \[
    h^1\bigl(\PP^{km+1}, \calI_W(j)\bigr) \ge \max(0, k - j - 1) \quad (\forall\, j \ge 0), \qquad \reg(W) \ge k - 1,
  \]
  with exact equality $\reg(Z) = k - 1$ for all $k \ge 3$ (and $\reg(Z) = 2$ for $k = 2$) attained by the natural apolar scheme $Z = \bigsqcup_{r=1}^k Z_r$ of Section~\ref{sec:setup}.
  \item \textbf{Negative resolution in every degree $d \ge 3$:} Taking $k = d+2$ produces a degree-$d$ form whose \emph{every} minimal apolar scheme fails $d$-regularity ($\reg(W) \ge d+1 > d$), answering Bernardi--Oneto--Taufer Question~1, AGATES Problem~4, and (since $Z$ is evinced by a minimal-length GAD of $F_{k,m}^{(d)}$) the first question of AGATES Problem~6 in the negative. Letting $k \to \infty$ at any fixed $d \ge 3$ proves that the regularity of minimal apolar schemes is unbounded as the number of variables grows, answering Bernardi--Oneto--Taufer Question~2 in the negative and ruling out any uniform degree cutoff $R(d)$ for \cite[Algorithm~3]{BT20}.
  \item \textbf{Uniqueness versus continuous moduli:} For $(d,k) = (3,2)$, the natural scheme $Z$ is the strictly unique minimal apolar scheme of $F_{2,m}^{(3)}$. Conversely, for every $d \ge 3$ and every $k \ge d+1$, $F_{k,m}^{(d)}$ admits an explicit affine family of pairwise distinct minimal apolar schemes of dimension at least $(k-d)km$, all supported on $S$, all local Gorenstein $(1,m,1)$, and all satisfying $\reg(W) \ge k-1$.
\end{enumerate}
\end{theorem}

Notice how tightly Theorem~\ref{thm:main} sits against the positive theory of \cite{BOT24}: closing \cite[\S6]{BOT24}, Bernardi, Oneto, and Taufer observed that their positive results ``restrict the identikit of a possible example providing a negative answer to Question~1 to have some component of high multiplicity.'' Indeed, minimal reduced schemes (socle degree~$0$) and minimal tangential $2$-jets (socle degree~$1$, \cite[Proposition~5.9]{BOT24}) are always $d$-regular, whereas the local components $W_{p_r}$ in Theorem~\ref{thm:main} have high multiplicity $m+2$ and local Hilbert function $(1,m,1)$---socle degree~$2$, the very next local Artinian Gorenstein stratum. Moreover, $d = 3$ is the exact sharp degree threshold:

\begin{theorem}[Exact Degree Sharpness at $d \le 2$]\label{thm:d2}
Let $d \in \{1,2\}$ and $F \in \calS_d \setminus \{0\}$. Then every $0$-dimensional scheme $W$ evincing $\crank(F)$ satisfies $\reg(W) \le d - 1 < d$ (and in particular is $d$-regular). Thus $d = 3$ is the exact sharp degree threshold for both Question~1 and Question~2.
\end{theorem}

Note that under Castelnuovo--Mumford ideal-sheaf regularity $\reg_{\mathrm{CM}}(\calI_W) = \reg(W) + 1$, Theorem~\ref{thm:d2} gives $\reg_{\mathrm{CM}}(\calI_W) \le d$ for $d \in \{1,2\}$, whereas Theorem~\ref{thm:main} at $k = d+2$ yields $\reg_{\mathrm{CM}}(\calI_W) \ge d+2 > d$ for every $d \ge 3$; hence $d = 3$ is the exact sharp threshold for the bound $\le d$ under both regularity conventions.

\needspace{10\baselineskip}
Finally, we show that the block-rank parameter $m$ in $F_{k,m}^{(3)}$ cannot be lowered to $m = 2$ without breaking Theorem~\ref{thm:main}'s combined conclusion of length $k(m+2)$ and forced $k$-point collinear support:

\begin{theorem}[Failure of Length-$4k$ Support-Forcing and Universal Irregularity at $m = 2$, $d = 3$]\label{thm:m2}
For every $k \ge 5$, the cubic form $F_{k,2}^{(3)} = \sum_{r=1}^k L_r(U_{r,1}^2 + U_{r,2}^2)$ admits a \textbf{$3$-regular} apolar scheme $W$ of length $4k = k(2+2) = \len(Z)$ supported on only $4$ collinear points $\{p_1,p_2,p_3,p_4\} \subset L$. Hence $m \ge 3$ is strictly necessary for Theorem~\ref{thm:main}'s combined conclusion of length $k(m+2)$ and forced support / universal non-$3$-regularity in the family $F_{k,m}^{(3)}$: at $m = 2$, either $\crank(F_{k,2}^{(3)}) < 4k$, or $\crank(F_{k,2}^{(3)}) = 4k$ and $W$ is a $3$-regular minimal apolar scheme.
\end{theorem}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}p{4.4cm} >{\raggedright\arraybackslash}p{5.8cm} @{}}
\toprule
\textbf{Regime / Question} & \textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
\textbf{Minimal apolar schemes, $d \ge 3$ (BOT Q1, AGATES Prob.~4 \& 6(1))} & \textbf{Open} (existence of any non-$d$-regular minimal scheme unknown) & \textbf{Disproved in full:} for every $d \ge 3$, explicit forms have \emph{no} $d$-regular minimal apolar scheme (Theorem~\ref{thm:main}) \\
\textbf{Uniform bound $R(d)$ for $d \ge 3$ (BOT Q2)} & \textbf{Open} (cutoff for \cite[Algorithm~3]{BT20} unknown) & \textbf{Disproved in full:} $\sup \reg(W) = \infty$ for every $d \ge 3$; no degree-only cutoff $R(d)$ exists (Theorem~\ref{thm:main}) \\
Degrees $d \in \{1, 2\}$, all minimal apolar schemes & Elementary / implicit ($d$-regular) & \textbf{Sharp threshold:} $\reg(W) \le d-1$ always (Theorem~\ref{thm:d2}) \\
Block rank $m=2$ in $F_{k,m}^{(3)}$ ($k \ge 5$) & --- & \textbf{Sharpness:} $3$-regular length-$4k$ apolar scheme on $4$ collinear points (Theorem~\ref{thm:m2}) \\
Minimal tangential ($2$-jet) & Always $d$-regular \cite[Prop.~5.9]{BOT24} & Unchanged (socle degree~$1$; sharp contrast with our socle-degree-$2$ family) \\
Short irredundant/minimal schemes ($\len(W) \le 2d{+}1$) & Always $d$-regular \cite[Prop.~5.12]{BOT24} & Unchanged (gives cubic lower bound $\crank \ge 8$; our cubic upper bound is $2315 = \crank(F_{5,461}^{(3)})$, Theorem~\ref{thm:main} and Section~\ref{sec:discussion}) \\
Irredundant (non-minimal) schemes (AGATES Prob.~5) & Non-$d$-regular examples \cite[Ex.~5.8, 5.10]{BOT24}; unbounded regularity \cite{snt26} & Cleanly distinguished: irredundancy does \emph{not} imply cactus-rank length minimality \\
\bottomrule
\end{tabular}
\caption{Direct before-and-after comparison on the regularity of apolar schemes for degree-$d$ forms.}
\label{tab:before-after}
\end{table}

\subsection{Overview of the proof architecture}

Our proof is elementary and self-contained. Four ingredients drive Theorem~\ref{thm:main}:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item \textbf{Collinear subscheme obstruction (Lemma~\ref{lem:subscheme}):} If a $0$-dimensional scheme $W$ contains $k$ distinct collinear points $S \subset L \cong \PP^1$ in its support, then the reduced scheme $S$ embeds scheme-theoretically into $W$, forcing $h^1(\calI_W(j)) \ge h^1(\calI_S(j)) = \max(0, k-j-1)$ and $\reg(W) \ge k-1$. Thus the entire problem reduces to forcing $S \subseteq \Supp(W)$ for every apolar scheme $W$ of length $\le k(m+2)$.
  \item \textbf{Colon-ideal reduction from all $d \ge 4$ to $d = 3$ (Proposition~\ref{prop:reduction}):} Differentiating $F_{k,m}^{(d)}$ by $G^{d-3}$ for a generic $G \in P^*$ and taking the saturated colon ideal $(I(W) : G^{d-3})$ transfers exact cactus rank, forced support, and local $(1,m,1)$ classification verbatim from $d=3$ to every $d \ge 4$.
  \item \textbf{Exact degree-$\le 3$ Artinian duality, unit-invariance, and zero-surplus collapse (Section~\ref{sec:core}):} For a general local scheme $W_q$ with $\frakm_q^4 \neq 0$, apolarity to a cubic $F_q$ does \emph{not} mean the dehomogenization $\tilde f_q$ lies in $J_q^\perp$ (Appendix~\ref{app:truncation} exhibits explicit $7$-jet and Jordan-block failures). Instead, we work strictly with exact degree-$\le 3$ evaluations of a local linear functional $\Lambda_q \in A_q^*$. Combining this with a global surplus-overlap ceiling $D_{\mathrm{big}} + \Omega \le 2k$ (Lemma~\ref{lem:budget}), a rank-nullity bound for off-line points (Lemma~\ref{lem:offline}), a curvilinear-safe collapse of zero-surplus components via essential spaces (Lemma~\ref{lem:s0}), and a local-ring unit-automorphism pigeonhole on the line $L$ (Lemma~\ref{lem:online}) forces $S \subseteq \Supp(W)$ as soon as $m > k^3 + 11k^2 + 12k$.
  \item \textbf{Socle rank additivity and pencil diagonalization (Section~\ref{sec:proof-main}):} Once $S \subseteq \Supp(W)$, the socle rank bound $\rank(H_U(F_{p_s})(x)) \le \len(W_{p_s}) - 2$ (Lemma~\ref{lem:socle}) pins down $\crank(F) = k(m+2)$ in one inequality, eliminates every off-line and extra on-line component, forces each $W_{p_s}$ to be local Gorenstein $(1,m,1)$ supported on $U_s$, and separates strict uniqueness at $(3,2)$ from the $(k-d)km$-dimensional affine moduli family for $k \ge d+1$.
\end{enumerate}

\section{Conventions, the Natural Apolar Scheme \texorpdfstring{$Z$}{Z}, and Reduction to Cubics}\label{sec:setup}

Throughout, $\kk$ is an algebraically closed field of characteristic~$0$. For a finite-dimensional $\kk$-vector space $V$, let $\calS := \Sym^\bullet(V)$ and $\calR := \Sym^\bullet(V^*)$, where $\calR$ acts on $\calS$ by partial differentiation, denoted $h \circ F$ ($h \in \calR$, $F \in \calS$). For $F \in \calS_d$, its \emph{apolar ideal} is $\Ann(F) := \{h \in \calR : h \circ F = 0\}$. For a closed $0$-dimensional subscheme $W \subset \PP(V)$ with saturated homogeneous ideal $I(W) \subset \calR$, we write $\HF_W(j) := \dim_{\kk}(\calR/I(W))_j$ for its Hilbert function and $\len(W) := \dim_{\kk} H^0(W,\calO_W) = \HF_W(j)$ ($j \gg 0$) for its length. By the Apolarity Lemma for (possibly non-reduced) $0$-dimensional schemes (finite-dimensional duality between $\calR_d$ and $\calS_d$, \cite[Lemma~1]{BJMR18}, \cite[Lemma~2.3]{BOT24}), $W$ is apolar to $F$ ($I(W) \subseteq \Ann(F)$) if and only if $F \in I(W)_d^\perp := \{G \in \calS_d : I(W)_d \circ G = 0\}$.

Recall the setup of~\eqref{eq:Fkm}: $V = P \oplus U$ with $P = \Span_{\kk}\{X_0, X_1\}$ and $U = \bigoplus_{r=1}^k U_r$, $U_r = \Span_{\kk}\{U_{r,1},\dots,U_{r,m}\}$. Let $Y_0, Y_1, V_{r,i} \in V^*$ be the dual basis to $X_0, X_1, U_{r,i}$, and let $\pi_U : V \twoheadrightarrow U$ be the projection with kernel~$P$. For each $r \in \{1,\dots,k\}$, choose $\mu_r \in P^* \setminus \{0\}$ with $\mu_r \circ L_r = 0$, and define the homogeneous ideal $I(Z_r) \subset \calR$ by
\begin{multline}\label{eq:IZr}
  I(Z_r) := \Bigl(\mu_r,\; \{V_{s,j} : s \neq r,\, 1 \le j \le m\},\\
  \{V_{r,i} V_{r,j} : 1 \le i < j \le m\},\; \{V_{r,i}^2 - V_{r,1}^2 : 2 \le i \le m\},\; V_{r,1}^3\Bigr).
\end{multline}
Let $Z_r := \Proj(\calR/I(Z_r)) \subset \PP(V)$ and $Z := \bigsqcup_{r=1}^k Z_r$, with $I(Z) := \bigcap_{r=1}^k I(Z_r)$. Figure~\ref{fig:geometry} illustrates the projective geometry of $Z \subset \PP^{km+1}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\sffamily, scale=0.95]
  \draw[black!18, rounded corners=6pt, fill=black!1.5] (0.0, 0.0) rectangle (14.8, 5.75);
  \node[anchor=north west, font=\sffamily\footnotesize\bfseries, text=black!70] at (0.35, 5.58)
    {Projective space $\PP(V) = \PP(P \oplus U_1 \oplus \cdots \oplus U_k) \cong \PP^{km+1}$};

  \draw[line width=1.8pt, color=accentblue] (0.65, 1.35) -- (9.95, 1.35);
  \draw[line width=1.8pt, color=accentblue] (11.25, 1.35) -- (14.15, 1.35);

  \foreach \x/\idx in {1.90/1, 5.10/2, 8.30/3, 12.85/k}{
    \fill[newredfill, fill opacity=0.55, draw=newred, line width=1.05pt]
      (\x, 2.75) ellipse (0.76cm and 1.18cm);
    \draw[newred!85!black, -{Stealth[length=4pt]}, line width=0.8pt] (\x, 1.35) -- (\x-0.44, 3.25);
    \draw[newred!85!black, -{Stealth[length=4pt]}, line width=0.8pt] (\x, 1.35) -- (\x, 3.55);
    \draw[newred!85!black, -{Stealth[length=4pt]}, line width=0.8pt] (\x, 1.35) -- (\x+0.44, 3.25);
    \fill[newred] (\x, 1.35) circle (3.2pt);
    \node[font=\sffamily\footnotesize\bfseries, text=newred!90!black] at (\x, 0.94) {$p_{\idx} = [L_{\idx}]$};
    \node[font=\sffamily\scriptsize, align=center, text=black!85] at (\x, 4.52)
      {$Z_{\idx} \subset \PP(\kk L_{\idx} \oplus U_{\idx})$\\[-1pt] \textbf{$(1,m,1)$,\; $\mathrm{len}\,{=}\,m{+}2$}};
  }
  \node[font=\sffamily\Large\bfseries, text=accentblue] at (10.60, 1.35) {$\cdots$};
  \node[font=\sffamily\large, text=newred!70!black] at (10.60, 2.75) {$\cdots$};

  \node[font=\sffamily\scriptsize, text=accentblue!90!black, align=center] at (7.40, 0.38)
    {Collinear axis $L = \PP(P) \cong \PP^1$ carries $S = \{p_1,\dots,p_k\}$;\\ every minimal apolar scheme $W$ satisfies $\Supp(W) = S$ and $\len(W_{p_r}) = m{+}2$.};
\end{tikzpicture}
\caption{Projective geometry of the counterexample family $F_{k,m}^{(d)} = \sum_{r=1}^k L_r^{d-2} Q_r$ and its natural minimal apolar scheme $Z = \bigsqcup_{r=1}^k Z_r$. The $k$ collinear support points $p_1,\dots,p_k \in L = \PP(P)$ generate the global regularity obstruction $\reg(W) \ge k-1$, while the $k$ pairwise orthogonal $m$-dimensional quadrics $Q_r = \sum_{i=1}^m U_{r,i}^2$ lock every minimal apolar scheme onto $S$ once $m > k^3 + 11k^2 + 12k$.}
\label{fig:geometry}
\end{figure}

\begin{lemma}[Saturation, Apolarity, Exact Hilbert Function, and GAD Structure of $Z$]\label{lem:Z}
For all $d \ge 3$, $k \ge 1$, and $m \ge 1$:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=2pt]
  \item $I(Z_r)$ is saturated, $\Supp(Z_r) = \{p_r\}$, $\len(Z_r) = m+2$, and $\calO_{Z_r,p_r}$ is local Artinian Gorenstein with local Hilbert function $(1,m,1)$. Consequently, $I(Z)$ is saturated and $\len(Z) = k(m+2)$.
  \item $I(Z) \subseteq \Ann\bigl(F_{k,m}^{(d)}\bigr)$, so $\crank\bigl(F_{k,m}^{(d)}\bigr) \le k(m+2)$. Moreover, $Z_r$ is the natural apolar scheme to $L_r^{d-2} Q_r$ supported at $[L_r]$ (in the sense of \cite[Definitions~3.1 and~3.8]{BOT24}), so $Z = \bigsqcup_{r=1}^k Z_r$ is evinced by the GAD~\eqref{eq:Fkm}.
  \item For every $j \ge 2$,
  \[
    I(Z_r)_j^\perp = \Span_{\kk}\bigl\{L_r^j,\; L_r^{j-1} U_{r,1}, \dots, L_r^{j-1} U_{r,m},\; L_r^{j-2} Q_r\bigr\},
  \]
  and the Hilbert function of $Z$ is
  \[
    \HF_Z(0) = 1, \qquad \HF_Z(1) = km + \min(k,2), \qquad \HF_Z(j) = k(m+1) + \min(k, j+1) \quad (\forall\, j \ge 2).
  \]
  In particular, $\reg(Z) = \max(2, k-1)$, and for $k \ge d+2$,
  \[
    \HF_Z(d) = k(m+1) + d + 1 = \len(Z) - (k - d - 1) < \len(Z).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $N_r \in P^*$ with $N_r \circ L_r = 1$, so $\calR = \kk[N_r, \mu_r, \{V_{s,j}\}]$. Because $N_r$ appears in no generator of $I(Z_r)$, we have a graded isomorphism $\calR/I(Z_r) \cong \kk[N_r] \otimes_{\kk} A_r$, where
\[
  A_r := \kk[V_{r,1},\dots,V_{r,m}] \big/ \bigl(V_{r,i} V_{r,j}\;(i<j),\; V_{r,i}^2 - V_{r,1}^2,\; V_{r,1}^3\bigr)
\]
is a graded local Artinian Gorenstein algebra of graded dimensions $(1,m,1)$, total dimension $m+2$, and unique socle generator $\overline{V_{r,1}^2}$. Because $N_r$ is a non-zerodivisor on $\kk[N_r] \otimes_{\kk} A_r$, the ideal $I(Z_r)$ is saturated, $\Supp(Z_r) = V(\mu_r, \{V_{s,j}\}) = \{p_r\}$, and $\HF_{Z_r}(j) = \dim_{\kk}(A_r)_{\le j}$ equals $1$ ($j=0$), $m+1$ ($j=1$), and $m+2$ ($j \ge 2$). Since $p_1,\dots,p_k$ are pairwise distinct, $I(Z) = \bigcap_{r=1}^k I(Z_r)$ is saturated and $\len(Z) = \sum_{r=1}^k \len(Z_r) = k(m+2)$.

(2) Each generator of $I(Z_r)$ directly annihilates $L_r^{d-2} Q_r$: $\mu_r \circ L_r = 0$, $V_{s,j} \circ (L_r^{d-2} Q_r) = 0$ ($s \neq r$), $V_{r,i} V_{r,j} \circ Q_r = 0$ ($i < j$), $(V_{r,i}^2 - V_{r,1}^2) \circ Q_r = 2 - 2 = 0$, and $V_{r,1}^3 \circ Q_r = 0$. Hence $L_r^{d-2} Q_r \in I(Z_r)_d^\perp \subseteq I(Z)_d^\perp$, so $F_{k,m}^{(d)} \in I(Z)_d^\perp$. Furthermore, \eqref{eq:Fkm} is a generalized additive decomposition (GAD) in the sense of \cite[Definition~3.7]{BOT24}, i.e.\ a sum $\sum_{r=1}^k L_r^{d-k_r} G_r$ with pairwise non-proportional $L_r \in \calS_1$, $k_r = 2 \in [0,d]$, and $L_r \nmid Q_r$. Under the local dehomogenization at $L_r = 1$ (converting partial differentiation to contraction on divided powers via \cite[\S2.1, \S3.1]{BOT24} and \cite[\S4]{BJMR18}), the summand $L_r^{d-2} Q_r$ corresponds to $(d-2)!\, Q_r$, whose annihilator in $\kk[\mu_r, U^*]$ is literally $I(Z_r)|_{N_r=1}$; homogenizing recovers $I(Z_r)$, so $Z_r$ is the natural apolar scheme to $L_r^{d-2} Q_r$ at $[L_r]$ (\cite[Definition~3.1]{BOT24}) and $Z = \bigsqcup_{r=1}^k Z_r$ is the scheme evinced by the GAD~\eqref{eq:Fkm} (\cite[Definition~3.8]{BOT24}). Since every GAD-evinced scheme is apolar (\cite[Lemma~3.9]{BOT24}), once Theorem~\ref{thm:main}(1) establishes $\crank(F_{k,m}^{(d)}) = k(m+2) = \len(Z)$, the GAD~\eqref{eq:Fkm} has minimal length, and every minimal-length GAD of $F_{k,m}^{(d)}$ evinces a minimal apolar scheme of regularity $\ge k-1$.

(3) For $j \ge 2$, the $m+2$ linearly independent forms $L_r^j$, $L_r^{j-1} U_{r,1}, \dots, L_r^{j-1} U_{r,m}$, $L_r^{j-2} Q_r$ are each annihilated by all generators of $I(Z_r)$; since $\dim I(Z_r)_j^\perp = \HF_{Z_r}(j) = m+2$, they form a basis of $I(Z_r)_j^\perp$. Similarly $I(Z_r)_1^\perp = \kk L_r \oplus U_r$. By finite-dimensional duality, $I(Z)_j^\perp = (\bigcap_{r=1}^k I(Z_r)_j)^\perp = \sum_{r=1}^k I(Z_r)_j^\perp$. For $j = 1$, $\sum_{r=1}^k (\kk L_r \oplus U_r) = \Span\{L_1,\dots,L_k\} \oplus U$ has dimension $\min(k,2) + km$. For $j \ge 2$, the $k(m+1)$ forms $\{L_r^{j-1} U_{r,i},\; L_r^{j-2} Q_r\}$ lie in pairwise disjoint bidegree and block summands of $\Sym^j(P \oplus U)$ with positive $U$-degree, while $\{L_1^j,\dots,L_k^j\} \subset \Sym^j(P)$ has $U$-degree~$0$ and dimension $\min(k, j+1)$ (since $p_1,\dots,p_k$ are $k$ distinct points on $\PP^1$, by Vandermonde non-degeneracy). Thus $\HF_Z(j) = k(m+1) + \min(k, j+1)$ for all $j \ge 2$, which first equals $k(m+2)$ at $j = \max(2, k-1)$.
\end{proof}

\begin{lemma}[Subscheme Regularity Obstruction]\label{lem:subscheme}
Let $W \subset \PP(V)$ be any $0$-dimensional scheme whose support contains the $k$ distinct collinear points $S = \{p_1,\dots,p_k\} \subset L$. Then
\[
  h^1\bigl(\PP(V), \calI_W(j)\bigr) \ge h^1\bigl(\PP(V), \calI_S(j)\bigr) = \max(0, k - j - 1) \qquad (\forall\, j \ge 0),
\]
and consequently $\reg(W) \ge k - 1$.
\end{lemma}

\begin{proof}
Since $S$ is reduced, $S \subseteq \Supp(W)$ implies $S \subseteq W$ scheme-theoretically, i.e.\ $\calI_W \subseteq \calI_S$. In the short exact sequence $0 \to \calI_W \to \calI_S \to \calI_S/\calI_W \to 0$, the cokernel $\calI_S/\calI_W$ is supported on the $0$-dimensional scheme $W$, so $H^1(\PP(V), (\calI_S/\calI_W)(j)) = 0$ for all $j \in \Z$. Hence $H^1(\PP(V), \calI_W(j)) \twoheadrightarrow H^1(\PP(V), \calI_S(j))$ is surjective for every $j \in \Z$. For $k$ distinct collinear points $S \subset L \cong \PP^1$ and any integer $j \ge 0$, $\HF_S(j) = \min(k, j+1)$, so $h^1(\calI_S(j)) = k - \HF_S(j) = \max(0, k - j - 1)$, which is strictly positive for all $0 \le j \le k-2$; hence $\reg(W) \ge k-1$.
\end{proof}

\begin{proposition}[Colon-Ideal Reduction from All Degrees $d \ge 4$ to $d = 3$]\label{prop:reduction}
Fix $d \ge 4$, $k \ge 2$, and $m \ge 1$. If parts~\textup{(1)} and~\textup{(2)} of Theorem~\ref{thm:main} hold for the cubic form $F_{k,m}^{(3)}$, then parts~\textup{(1)}, \textup{(2)}, and~\textup{(3)} of Theorem~\ref{thm:main} hold verbatim for the degree-$d$ form $F_{k,m}^{(d)}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:Z}(2), $\crank(F_{k,m}^{(d)}) \le k(m+2)$. Let $W \subset \PP(V)$ be any $0$-dimensional scheme apolar to $F_{k,m}^{(d)}$ with $\len(W) \le k(m+2)$. Since $\kk$ is infinite, choose $G \in P^* \setminus \bigcup_{r=1}^k \kk \mu_r$, so $G \circ L_r \neq 0$ for all $r = 1,\dots,k$. Form the colon ideal
\[
  I' := \bigl(I(W) : G^{d-3}\bigr) = \bigl\{h \in \calR : G^{d-3} h \in I(W)\bigr\}.
\]
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item \emph{Saturation, non-emptiness, and length:} Because $I(W)$ is homogeneous and saturated and $G^{d-3}$ is homogeneous, $I'$ is homogeneous and saturated (if $\calR_+^t h \subseteq I'$, where $\calR_+ = \bigoplus_{j \ge 1}\calR_j$ is the irrelevant ideal, then $\calR_+^t G^{d-3} h \subseteq I(W) \implies G^{d-3} h \in I(W) \implies h \in I'$). Since $G^{d-3} \circ F_{k,m}^{(d)} \neq 0$ (by Step~3 below), $G^{d-3} \notin \Ann(F_{k,m}^{(d)}) \supseteq I(W)$, so $1 \notin I'$. Because $I(W) \subseteq I' \subsetneq \calR$, the closed subscheme $W' := \Proj(\calR/I') \subseteq W$ is nonempty and $0$-dimensional with $\len(W') \le \len(W) \le k(m+2)$.
  \item \emph{Apolarity to the derivative:} For every $h \in I'$, $h \circ (G^{d-3} \circ F_{k,m}^{(d)}) = (h G^{d-3}) \circ F_{k,m}^{(d)} = 0$ because $h G^{d-3} \in I(W) \subseteq \Ann(F_{k,m}^{(d)})$. Thus $I' \subseteq \Ann(G^{d-3} \circ F_{k,m}^{(d)})$.
  \item \emph{Diagonal rescaling to $F_{k,m}^{(3)}$:} Differentiating $d-3$ times gives
  \[
    G^{d-3} \circ F_{k,m}^{(d)} = \sum_{r=1}^k c_r L_r Q_r, \qquad c_r := (d-2)!\,(G \circ L_r)^{d-3} \in \kk^\times.
  \]
  Since $\kk = \overline{\kk}$, define the linear automorphism $\tau \in \GL(V)$ fixing $P$ pointwise and sending $U_{r,i} \mapsto c_r^{-1/2} U_{r,i}$. Then $\Sym^3(\tau)(G^{d-3} \circ F_{k,m}^{(d)}) = F_{k,m}^{(3)}$, and the contragredient $\tau^\vee := (\tau^*)^{-1} \in \GL(V^*)$ preserves the differentiation pairing: $(\tau^\vee \cdot h) \circ (\tau \cdot F) = \tau \cdot (h \circ F)$. Hence the saturated ideal $J := \tau^\vee(I') \subset \calR$ defines a $0$-dimensional scheme $\tau(W') \subset \PP(V)$ apolar to $F_{k,m}^{(3)}$ with $\len(\tau(W')) = \len(W') \le \len(W) \le k(m+2)$.
  \item \emph{Transfer of cactus rank, support, and local structure:} By parts~(1)--(2) of Theorem~\ref{thm:main} for $d=3$, $\len(W') = \len(\tau(W')) \ge k(m+2)$. Combined with $\len(W') \le \len(W) \le k(m+2)$, this forces $\len(W) = \len(W') = k(m+2)$, proving $\crank(F_{k,m}^{(d)}) = k(m+2)$. Moreover, $I(W) \subseteq I'$ are saturated homogeneous ideals of $0$-dimensional schemes of equal length, so $I(W)_j = I'_j$ for all $j \gg 0$ and hence $I(W) = I'$, i.e.\ $W = W'$. Since $\tau$ is a projective automorphism fixing $P$ pointwise (hence fixing every $p_r \in S$) and preserving local isomorphism types of connected components, $\Supp(W) = \tau^{-1}(\Supp(\tau(W'))) = S$ and $W = \bigsqcup_{r=1}^k W_{p_r}$ where each $W_{p_r}$ is local Gorenstein of length $m+2$ and local Artinian Hilbert function $(1,m,1)$. Part~(3) then follows immediately from Lemmas~\ref{lem:subscheme} and~\ref{lem:Z}(3). \qedhere
\end{enumerate}
\end{proof}

\section{Exact Artinian Duality and Core Cubic Lemmas}\label{sec:core}

By Proposition~\ref{prop:reduction}, it suffices to prove parts~(1)--(2) of Theorem~\ref{thm:main} for $d = 3$ (and part~(5) directly for all $d \ge 3$). Fix $d = 3$, $k \ge 2$, and $F := F_{k,m}^{(3)} = \sum_{r=1}^k L_r Q_r \in \Sym^3(V)$.

For any $G \in \Sym^3(V)$, write its $(P, U)$-bidegree decomposition as $G = \Pi_{3,0}(G) + \Pi_{2,1}(G) + \Pi_{1,2}(G) + \Pi_{0,3}(G)$. For $F$, we have $\Pi_{3,0}(F) = \Pi_{2,1}(F) = \Pi_{0,3}(F) = 0$ and $\Pi_{1,2}(F) = F$. For any $x \in P^*$, let $H_U(G)(x) \in \Sym^2(U)$ denote the symmetric bilinear form on $U^* \times U^*$ defined by
\[
  H_U(G)(x)(\xi, \eta) := (x \xi \eta) \circ \Pi_{1,2}(G) = (x \xi \eta) \circ G \qquad (\xi, \eta \in U^*).
\]
For $F = F_{k,m}^{(3)}$, $H_U(F)(x)(\xi, \eta) = \sum_{r=1}^k 2 L_r(x) Q_r(\xi, \eta)$, where $Q_r(\xi, \eta) := \sum_{i=1}^m \xi(U_{r,i})\eta(U_{r,i}) = \frac{1}{2}(\xi\eta \circ Q_r)$ is the symmetric bilinear form associated to $Q_r$.

\subsection{Exact Artinian duality at a local component}

Let $W_q \subset \PP(V)$ be a local $0$-dimensional scheme supported at $q = [\ell_q]$ ($\ell_q \in V \setminus \{0\}$). Choose any complement $V = \kk\ell_q \oplus H_q$, and let $(y_0, H_q^*)$ be the dual decomposition of $V^*$ (so $y_0(\ell_q) = 1$, $y_0|_{H_q} = 0$, and $H_q^*(\ell_q) = 0$). Since $W_q$ is supported at $q$, $y_0$ does not vanish at $q$ and is therefore a non-zerodivisor on $\calR/I(W_q)$. The local Artinian coordinate ring of $W_q$ is
\[
  A_q := \calO_{W_q, q} \cong \kk[H_q^*]/J_q, \qquad J_q := \bigl\{H|_{y_0=1} : H \in I(W_q)\bigr\},
\]
with maximal ideal $\frakm_q = (H_q^*)/J_q$ and $\dim_{\kk} A_q = \len(W_q)$. For $g \in \kk[H_q^*]$, write $\bar{g} \in A_q$ for its residue class. Because $I(W_q)$ is saturated and $y_0$ is a non-zerodivisor on $\calR/I(W_q)$, a homogeneous cubic $H = \sum_{a=0}^3 y_0^{3-a} H_a \in \calR_3$ ($H_a \in \Sym^a(H_q^*)$) lies in $I(W_q)_3$ if and only if $H|_{y_0=1} = \sum_{a=0}^3 H_a \in J_q \cap \kk[H_q^*]_{\le 3}$.

Write any $F_q \in \Sym^3(\kk\ell_q \oplus H_q)$ as $F_q = c_q \ell_q^3 + \ell_q^2 M_q + \ell_q Q_q + C_q = \sum_{a=0}^3 \ell_q^{3-a} F_{q,a}$, where $(F_{q,0}, F_{q,1}, F_{q,2}, F_{q,3}) := (c_q, M_q, Q_q, C_q)$ ($c_q \in \kk$, $M_q \in H_q$, $Q_q \in \Sym^2(H_q)$, $C_q \in \Sym^3(H_q)$), and set its divided-power dehomogenization $\tilde{f}_q := 6c_q + 2M_q + Q_q + C_q \in \kk[H_q]_{\le 3}$. Directly,
\[
  H \circ F_q = \sum_{a=0}^3 (y_0^{3-a} H_a) \circ \bigl(\ell_q^{3-a} F_{q,a}\bigr) = \bigl((H|_{y_0=1})(\partial) \circ \tilde{f}_q\bigr)(0).
\]
Hence $F_q \in I(W_q)_3^\perp$ if and only if the linear functional $g \mapsto (g(\partial) \circ \tilde{f}_q)(0)$ on $\kk[H_q^*]_{\le 3}$ vanishes on $J_q \cap \kk[H_q^*]_{\le 3}$, which by linear extension from $\kk[H_q^*]_{\le 3} / (J_q \cap \kk[H_q^*]_{\le 3}) \hookrightarrow A_q$ is equivalent to the existence of a \emph{linear functional $\Lambda_q \in A_q^*$} such that
\begin{equation}\label{eq:duality}
  \Lambda_q(\bar{g}) = \bigl(g(\partial) \circ \tilde{f}_q\bigr)(0) \qquad \forall\, g \in \kk[H_q^*]_{\le 3}.
\end{equation}
Crucially, every evaluation below applies~\eqref{eq:duality} \emph{strictly} to polynomials $g$ of total degree at most~$3$, never assuming $\tilde{f}_q \in J_q^\perp$ (which can fail whenever $\frakm_q^4 \neq 0$; see Appendix~\ref{app:truncation} for explicit curvilinear and Jordan-block counterexamples).

\subsection{Global decomposition and five core lemmas}

Let $W = \bigsqcup_{q \in \calS_W} W_q \subset \PP(V)$ be any $0$-dimensional scheme apolar to $F = F_{k,m}^{(3)}$ with $\len(W) \le k(m+2)$. By finite-dimensional duality $I(W)_3^\perp = \sum_{q \in \calS_W} I(W_q)_3^\perp$, write
\[
  F = \sum_{q \in \calS_W} F_q, \qquad F_q \in I(W_q)_3^\perp.
\]
Deleting any component $W_q$ with $F_q = 0$ strictly reduces $\len(W)$ while preserving apolarity to $F$ and keeping the support contained in the original support; hence without loss of generality $F_q \neq 0$ for every $q \in \calS_W$. Partition $\calS_W = \calA \sqcup \calB$, where $\calA := \calS_W \cap L$ (\emph{on-line}) and $\calB := \calS_W \setminus L$ (\emph{off-line}).

For each $q \in \calS_W$, let $E_q := \Ess(F_q) := \Span_{\kk}(\calR_2 \circ F_q) \subseteq V$ be the essential linear space of $F_q$ (the unique minimal subspace of $V$ with $F_q \in \Sym^3(E_q)$), and define
\[
  W_q^U := \pi_U(E_q) \subseteq U, \qquad d_q^U := \dim_{\kk}(W_q^U), \qquad \Delta(W_q) := \len(W_q) - d_q^U.
\]

\begin{lemma}[Global Surplus-Overlap Ceiling and Private Annihilators]\label{lem:budget}
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=2pt]
  \item For every $q = [\ell_q] \in \calS_W$, $\kk\ell_q + E_q \subseteq I(W_q)_1^\perp$, hence $\dim(\kk\ell_q + E_q) \le \HF_{W_q}(1) \le \len(W_q)$ and $\Delta(W_q) \ge 0$.
  \item For every on-line point $q \in \calA$, $\Delta(W_q) \ge \dim\bigl((\kk\ell_q + E_q) \cap P\bigr) \ge 1$.
  \item $\sum_{q \in \calS_W} W_q^U = U$, so $\Omega := \sum_{q \in \calS_W} d_q^U - km \ge 0$. Setting $\calS_{\mathrm{big}} := \{q \in \calS_W : \Delta(W_q) \ge 1\}$, $\calS_0 := \{q \in \calS_W : \Delta(W_q) = 0\}$, and $D_{\mathrm{big}} := \sum_{q \in \calS_{\mathrm{big}}} \Delta(W_q)$, we have $\calA \subseteq \calS_{\mathrm{big}}$, $\calS_0 \subseteq \calB$, and
  \begin{equation}\label{eq:budget}
    D_{\mathrm{big}} + \Omega = \len(W) - km \le 2k.
  \end{equation}
  \item For every $q \in \calS_W$, the private annihilator $K_q^{\mathrm{priv}} := \bigl(\sum_{q' \neq q} W_{q'}^U\bigr)^\perp \subseteq U^*$ satisfies $\dim_{\kk}(K_q^{\mathrm{priv}}) \ge d_q^U - \Omega$, and every $\xi \in K_q^{\mathrm{priv}}$ satisfies
  \begin{equation}\label{eq:priv}
    \xi \circ F_q = \xi \circ F.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Any $\xi \in I(W_q)_1$ vanishes at $q = [\ell_q]$ and satisfies $\xi \cdot \calR_2 \subseteq I(W_q)_3$, so $\xi \circ F_q$ is annihilated by $\calR_2$ and hence $\xi \circ F_q = 0$; thus $\xi \in (\kk\ell_q + E_q)^\perp$. Taking annihilators yields $\kk\ell_q + E_q \subseteq I(W_q)_1^\perp$, so $d_q^U \le \dim E_q \le \dim(\kk\ell_q + E_q) \le \HF_{W_q}(1) \le \len(W_q)$ and $\Delta(W_q) \ge 0$.

(2) If $q \in \calA$, then $\ell_q \in P = \ker(\pi_U)$, so $\pi_U(\kk\ell_q + E_q) = W_q^U$, giving $\Delta(W_q) \ge \dim(\kk\ell_q + E_q) - \dim W_q^U = \dim((\kk\ell_q + E_q) \cap P) \ge 1$.

(3) Any $\xi \in U^*$ vanishing on $\sum_q W_q^U$ vanishes on $P \oplus W_q^U \supseteq E_q$ for all $q$, so $\xi \circ F = \sum_q \xi \circ F_q = 0$, forcing $\xi = 0$ because every $Q_r$ is nondegenerate. Thus $\sum_q W_q^U = U$, $\Omega \ge 0$, and $D_{\mathrm{big}} + \Omega = \sum_q(\len(W_q) - d_q^U) + (\sum_q d_q^U - km) = \len(W) - km \le 2k$.

(4) We have $\dim(\sum_{q' \neq q} W_{q'}^U) \le \sum_{q' \neq q} d_{q'}^U = km + \Omega - d_q^U$, so $\dim K_q^{\mathrm{priv}} \ge km - (km + \Omega - d_q^U) = d_q^U - \Omega$. Every $\xi \in K_q^{\mathrm{priv}} \subseteq U^*$ annihilates $P \oplus W_{q'}^U \supseteq E_{q'}$ for all $q' \neq q$, so $\xi \circ F_{q'} = 0$ and $\xi \circ F_q = \xi \circ F$.
\end{proof}

\begin{lemma}[Symmetric Submatrix Rank, Local-Ring Unit-Invariance, and Socle Rank]\label{lem:socle}
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=2pt]
  \item For any symmetric bilinear form $M$ on $U^* \times U^*$ and any subspace $K \subseteq U^*$ of codimension $c$, $\rank(M) \le \rank(M|_{K \times K}) + 2c$.
  \item Let $(A,\frakm)$ be any finite-dimensional commutative local Artinian $\kk$-algebra, $y \in \frakm$, and $\Lambda \in A^*$. For $\lambda \in \kk$, define the symmetric bilinear form $B_\lambda(a,b) := \Lambda((1 + \lambda y)ab)$. Then $\ker(B_\lambda|_{\frakm \times \frakm}) = \ker(B_0|_{\frakm \times \frakm})$ is independent of $\lambda \in \kk$, and $\rank(B_\lambda|_{\frakm \times \frakm}) = \rank(B_0|_{\frakm \times \frakm})$ for all $\lambda \in \kk$.
  \item For every $q \in \calS_W$ and every $x \in P^*$:
  \begin{itemize}[leftmargin=1.4em, itemsep=1pt]
    \item if $q \in \calA$ and $H_U(F_q) \neq 0$, then $\len(W_q) \ge 2$ and $\rank(H_U(F_q)(x)) \le \len(W_q) - 2$;
    \item if $q \in \calB$, then $\rank(H_U(F_q)(x)) \le \len(W_q)$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choosing a complement $U^* = K \oplus K'$ ($\dim K' = c$), the block matrix $M = \bigl(\begin{smallmatrix} M_{KK} & 0 \\ 0 & 0 \end{smallmatrix}\bigr) + \bigl(\begin{smallmatrix} 0 & M_{KK'} \\ 0 & 0 \end{smallmatrix}\bigr) + \bigl(\begin{smallmatrix} 0 & 0 \\ M_{KK'}^T & M_{K'K'} \end{smallmatrix}\bigr)$ has rank at most $\rank(M_{KK}) + c + c$.

(2) Because $y \in \frakm$ is nilpotent, $u_\lambda := 1 + \lambda y \in A^\times$ is a unit, so multiplication by $u_\lambda$ is a $\kk$-linear automorphism of $\frakm$. Hence $a \in \ker(B_\lambda|_{\frakm}) \iff \Lambda(a \cdot u_\lambda b) = 0$ for all $b \in \frakm \iff \Lambda(a \cdot c) = 0$ for all $c \in \frakm \iff a \in \ker(B_0|_{\frakm})$.

(3) If $\len(W_q) = 1$, then $W_q$ is a reduced point ($F_q = c_q \ell_q^3$): for $q \in \calA$, $H_U(F_q) = 0$; for $q \in \calB$ ($\ell_q = p_q + u_q$), $\Pi_{1,2}(F_q) = 3c_q p_q u_q^2$ has rank $\le 1 = \len(W_q)$. Suppose now $\len(W_q) \ge 2$, so $\frakm_q \neq 0$. Let $r \ge 1$ be the largest integer with $\frakm_q^r \neq 0$; any nonzero $s \in \frakm_q^r \subseteq \soc(A_q) := \{a \in \frakm_q : a \cdot \frakm_q = 0\}$ satisfies $s \cdot \frakm_q = 0$.
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item For $q \in \calA$: pick $M_q \in P$ with $P = \langle \ell_q, M_q \rangle$ and set $H_q := \kk M_q \oplus U$. Writing $x = \ell_q(x) y_0 + M_q(x) y_{M_q} \in P^*$, every $\xi,\eta \in U^* \subset H_q^*$ satisfies $\bar{\xi},\bar{\eta} \in \frakm_q$, and by~\eqref{eq:duality} (exact degree $\le 3$):
  \[
    H_U(F_q)(x)(\xi,\eta) = (x\xi\eta) \circ F_q = \Lambda_q\bigl((\ell_q(x) + M_q(x)\bar{y}_{M_q})\bar{\xi}\bar{\eta}\bigr).
  \]
  Because $s \in \soc(A_q) \setminus \{0\}$ lies in the radical of $(a,b) \mapsto \Lambda_q((\ell_q(x) + M_q(x)\bar{y}_{M_q})ab)$ on $\frakm_q \times \frakm_q$, this bilinear form has rank at most $\dim\frakm_q - 1 = \len(W_q) - 2$, and pulling back along $U^* \to \frakm_q$ preserves this upper bound.
  \item For $q \in \calB$: write $\ell_q = p_q + u_q$ ($p_q \in P$, $u_q \in U \setminus \{0\}$), choose $U'_q \subset U$ with $U = \kk u_q \oplus U'_q$, and set $H_q := P \oplus U'_q$ (valid since $u_q \notin U'_q \implies \ell_q \notin H_q$). In the dual basis $(y_0, y_{X_0}, y_{X_1}, (U'_q)^*)$, we have $x = p_q(x) y_0 + x(X_0) y_{X_0} + x(X_1) y_{X_1}$, while every $\xi,\eta \in (U'_q)^* = U^* \cap u_q^\perp$ satisfies $\xi(\ell_q) = \eta(\ell_q) = 0$, hence $\xi,\eta \in H_q^*$ and $\bar{\xi},\bar{\eta} \in \frakm_q$. By~\eqref{eq:duality} (exact degree $\le 3$),
  \[
    H_U(F_q)(x)(\xi,\eta) = \Lambda_q\bigl((p_q(x) + \bar{x}_H)\bar{\xi}\bar{\eta}\bigr), \qquad \bar{x}_H := x(X_0)\bar{y}_{X_0} + x(X_1)\bar{y}_{X_1} \in \frakm_q.
  \]
  The same socle argument gives $\rank(H_U(F_q)(x)|_{(U'_q)^* \times (U'_q)^*}) \le \dim\frakm_q - 1 = \len(W_q) - 2$. Since $\codim_{U^*}((U'_q)^*) = 1$, part~(1) gives $\rank(H_U(F_q)(x)) \le (\len(W_q) - 2) + 2 = \len(W_q)$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Private-Annihilator Off-Line Bound]\label{lem:offline}
For every off-line point $q \in \calB$ (whether $\Delta(W_q) = 0$ or $\Delta(W_q) \ge 1$),
\begin{equation}\label{eq:offline}
  d_q^U \le \Delta(W_q) + 2\Omega + 5.
\end{equation}
\end{lemma}

\begin{proof}
Write $\ell_q = p_q + u_q$ ($p_q \in P$, $u_q \in U \setminus \{0\}$), choose $U = \kk u_q \oplus U'_q$, and set $H_q := P \oplus U'_q$. Decompose
\[
  F_q = c_q \ell_q^3 + \ell_q^2(M_q^P + M_q^{U'}) + \ell_q(Q_q^{PP} + Q_q^{PU'} + Q_q^{U'U'}) + (C_q^{PPP} + C_q^{PPU'} + C_q^{PU'U'} + C_q^{U'U'U'})
\]
by $(P, U'_q)$-bidegree. Expanding $\ell_q = p_q + u_q$ gives
\begin{align*}
  \Pi_{0,3}(F_q) &= c_q u_q^3 + u_q^2 M_q^{U'} + u_q Q_q^{U'U'} + C_q^{U'U'U'},\\
  \Pi_{1,2}(F_q) &= p_q Q_q^{U'U'} + C_q^{PU'U'} + u_q\bigl(3 c_q p_q u_q + 2 p_q M_q^{U'} + u_q M_q^P + Q_q^{PU'}\bigr).
\end{align*}
Set $K_q^\circ := \{\xi \in K_q^{\mathrm{priv}} : \xi(u_q) = 0\} \subseteq (U'_q)^*$, so $\dim K_q^\circ \ge d_q^U - \Omega - 1$. For every $\xi \in K_q^\circ$, \eqref{eq:priv} gives $\xi \circ \Pi_{0,3}(F_q) = \xi \circ \Pi_{0,3}(F) = 0$. Since $\xi(u_q) = 0$,
\[
  0 = u_q^2(\xi \circ M_q^{U'}) + u_q(\xi \circ Q_q^{U'U'}) + (\xi \circ C_q^{U'U'U'}) \in \kk u_q^2 \oplus (u_q \cdot U'_q) \oplus \Sym^2(U'_q),
\]
forcing $\xi \circ M_q^{U'} = 0$, $\xi \circ Q_q^{U'U'} = 0$, and $\xi \circ C_q^{U'U'U'} = 0$ for all $\xi \in K_q^\circ$. Plugging into $\xi \circ \Pi_{1,2}(F_q) = \xi \circ F$ gives $\xi \circ F = \xi \circ C_q^{PU'U'} + u_q(\xi \circ Q_q^{PU'})$.

Define $K_q^{\circ\circ} := \{\xi \in K_q^\circ : \xi \circ Q_q^{PU'} = 0\}$. Because $Q_q^{PU'} \in P \otimes U'_q$ and $\dim P = 2$, $K_q^{\circ\circ}$ has codimension at most~$2$ in $K_q^\circ$, so $t_q := \dim K_q^{\circ\circ} \ge d_q^U - \Omega - 3$. If $d_q^U \le \Omega + 3$, then~\eqref{eq:offline} holds trivially since $\Delta(W_q), \Omega \ge 0$; assume therefore $t_q \ge 1$. For every $\xi \in K_q^{\circ\circ}$:
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
  \item $\xi \circ Q_q^{U'U'} = 0$, so by~\eqref{eq:duality} (degree $2 \le 3$), $\Lambda_q(\bar{\xi}\bar{\eta}) = (\xi\eta) \circ Q_q^{U'U'} = 0$ for all $\eta \in (U'_q)^*$;
  \item $\xi \circ C_q^{PU'U'} = \xi \circ F = \sum_{r=1}^k L_r(\xi \circ Q_r) \in P \otimes U'_q$ (where $\xi \circ Q_r = 2\sum_{i=1}^m \xi(U_{r,i}) U_{r,i}$).
\end{itemize}
Choose $x_* \in P^*$ with $L_r(x_*) \neq 0$ for all $r = 1,\dots,k$, and write $x_* = p_q(x_*) y_0 + x_{*,H}$ with $x_{*,H} \in H_q^*$ ($\bar{x}_{*,H} \in \frakm_q$). For all $\xi \in K_q^{\circ\circ}$ and $\eta \in (U'_q)^*$, since $\Lambda_q(\bar{\xi}\bar{\eta}) = 0$, \eqref{eq:duality} (degree $3 \le 3$) gives
\[
  \Lambda_q(\bar{x}_{*,H}\bar{\xi}\bar{\eta}) = p_q(x_*)\Lambda_q(\bar{\xi}\bar{\eta}) + \Lambda_q(\bar{x}_{*,H}\bar{\xi}\bar{\eta}) = (x_*\xi\eta) \circ F_q = (x_*\xi\eta) \circ F = \eta\bigl(x_* \circ (\xi \circ F)\bigr).
\]
Because $\xi \mapsto x_* \circ (\xi \circ F) = \sum_{r=1}^k L_r(x_*)(\xi \circ Q_r)$ is a linear isomorphism $U^* \xrightarrow{\sim} U$ mapping $K_q^{\circ\circ}$ into $U'_q$, its image in $U'_q$ has dimension $t_q$; hence there exists a $t_q$-dimensional subspace $L^* \subseteq (U'_q)^*$ such that the pairing $(\xi,\eta) \mapsto \Lambda_q(\bar{x}_{*,H}\bar{\xi}\bar{\eta})$ on $K_q^{\circ\circ} \times L^*$ is nondegenerate (rank $t_q$).

Define the linear map $\Phi : \frakm_q \to (L^*)^*$ by $\Phi(a)(\eta) := \Lambda_q(a\bar{\eta})$. On $\bar{x}_{*,H}\cdot\overline{K_q^{\circ\circ}} \subseteq \frakm_q$, $\Phi$ surjects onto $(L^*)^*$, so $\rank(\Phi) = t_q$ and $\dim(\overline{K_q^{\circ\circ}}) = t_q$. On $\overline{K_q^{\circ\circ}} \subseteq \frakm_q$, $\Phi(\bar{\xi})(\eta) = \Lambda_q(\bar{\xi}\bar{\eta}) = 0$ for all $\eta \in L^*$, so $\overline{K_q^{\circ\circ}} \subseteq \ker(\Phi)$ and $\dim(\ker\Phi) \ge t_q$. By rank-nullity,
\[
  \len(W_q) = 1 + \dim(\frakm_q) = 1 + \rank(\Phi) + \dim(\ker\Phi) \ge 2t_q + 1 \ge 2(d_q^U - \Omega - 3) + 1 = 2d_q^U - 2\Omega - 5.
\]
Subtracting $d_q^U$ yields~\eqref{eq:offline}.
\end{proof}

\begin{lemma}[Curvilinear-Safe $\calS_0$-Collapse]\label{lem:s0}
Let $U_{\mathrm{big}} := \sum_{q \in \calS_{\mathrm{big}}} W_q^U \subseteq U$ and $U_{\mathrm{rem}} := U / U_{\mathrm{big}}$. Then
\begin{equation}\label{eq:s0}
  \dim_{\kk}(U_{\mathrm{rem}}) \le \Omega(2\Omega + 5) = 2\Omega^2 + 5\Omega.
\end{equation}
\end{lemma}

\begin{proof}
Let $\pi_{\mathrm{rem}} : U \twoheadrightarrow U_{\mathrm{rem}}$ be the quotient map and $\psi : \Sym^3(P \oplus U) \to \Sym^3(P \oplus U_{\mathrm{rem}})$ the induced map. For every $q \in \calS_{\mathrm{big}}$, $E_q \subseteq P \oplus U_{\mathrm{big}}$, so $\Pi_{0,3}(\psi(F_q)) = 0$. Since $\Pi_{0,3}(F) = 0$, we obtain
\begin{equation}\label{eq:s0sum}
  \sum_{q \in \calS_0} \Pi_{0,3}(\psi(F_q)) = 0 \qquad \text{in } \Sym^3(U_{\mathrm{rem}}).
\end{equation}
For every $q \in \calS_0$, $\Delta(W_q) = 0$ forces $d_q^U = \dim E_q = \len(W_q)$ by Lemma~\ref{lem:budget}(1), so $\ker(\pi_U|_{E_q}) = E_q \cap P = \{0\}$, i.e.\ $\pi_U|_{E_q} : E_q \xrightarrow{\sim} W_q^U$ is a linear isomorphism.

For each $q \in \calS_0$, set $\overline{W}_q := \pi_{\mathrm{rem}}(W_q^U) \subseteq U_{\mathrm{rem}}$ and $\calS_0' := \{q \in \calS_0 : \overline{W}_q \neq 0\}$. Put $R := \dim(U_{\mathrm{rem}}) = km - \dim(U_{\mathrm{big}})$, $\omega_{\mathrm{big}} := \sum_{q \in \calS_0} \dim(W_q^U \cap U_{\mathrm{big}})$, and $\omega_0 := \sum_{q \in \calS_0'} \dim(\overline{W}_q) - R \ge 0$ (since $\sum_{q \in \calS_0'} \overline{W}_q = U_{\mathrm{rem}}$). Then
\[
  \omega_{\mathrm{big}} + \omega_0 = \sum_{q \in \calS_0} d_q^U - (km - \dim U_{\mathrm{big}}) \le \sum_{q \in \calS_0} d_q^U + \sum_{q \in \calS_{\mathrm{big}}} d_q^U - km = \Omega.
\]
Fix a basis of $\overline{W}_q$ for each $q \in \calS_0'$; their disjoint union has $R + \omega_0$ vectors spanning $U_{\mathrm{rem}}$. Extract a basis $B$ of $U_{\mathrm{rem}}$ (size $R$), leaving $\omega_0$ leftover vectors. Let $\calT_{\mathrm{bad}} \subseteq \calS_0'$ be the set of $q \in \calS_0'$ that either (i) contribute at least one leftover vector ($\le \omega_0$ points), or (ii) satisfy $W_q^U \cap U_{\mathrm{big}} \neq \{0\}$ ($\le \omega_{\mathrm{big}}$ points). Then $|\calT_{\mathrm{bad}}| \le \omega_0 + \omega_{\mathrm{big}} \le \Omega$. Since every $q \in \calS_0 \subseteq \calB$ has $\Delta(W_q) = 0$, Lemma~\ref{lem:offline} gives $d_q^U \le 2\Omega + 5$, so
\[
  Z_{\mathrm{bad}} := \sum_{q \in \calT_{\mathrm{bad}}} \overline{W}_q \subseteq U_{\mathrm{rem}} \qquad \text{satisfies} \qquad \dim_{\kk}(Z_{\mathrm{bad}}) \le \sum_{q \in \calT_{\mathrm{bad}}} d_q^U \le \Omega(2\Omega + 5).
\]
Set $\calT_{\mathrm{good}} := \calS_0' \setminus \calT_{\mathrm{bad}}$. Then:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item The subspaces $\{\overline{W}_q : q \in \calT_{\mathrm{good}}\}$ are spanned by pairwise disjoint subsets of the basis $B$, hence form a direct sum $\bigoplus_{q \in \calT_{\mathrm{good}}} \overline{W}_q \subseteq U_{\mathrm{rem}}$.
  \item For every $q \in \calT_{\mathrm{good}}$, $W_q^U \cap U_{\mathrm{big}} = \{0\}$, so $\pi_{\mathrm{rem}} \circ \pi_U|_{E_q} : E_q \xrightarrow{\sim} \overline{W}_q$ is a linear isomorphism. Therefore $\Sym^3(\pi_{\mathrm{rem}} \circ \pi_U|_{E_q}) : \Sym^3(E_q) \xrightarrow{\sim} \Sym^3(\overline{W}_q)$ sends $F_q \mapsto \Pi_{0,3}(\psi(F_q))$, preserving essential spaces: $\Ess(\Pi_{0,3}(\psi(F_q))) = \overline{W}_q$.
  \item Because essential spaces of a direct sum of homogeneous forms on direct-sum summands add directly (for $G = \sum_i G_i \in \bigoplus_i \Sym^3(W_i)$, $\Sym^2((\bigoplus_i W_i)^*) \circ G = \bigoplus_i (\Sym^2(W_i^*) \circ G_i)$), and every term with $q \in \calS_0 \setminus \calS_0'$ vanishes since $\overline{W}_q = 0$, \eqref{eq:s0sum} gives
  \[
    \bigoplus_{q \in \calT_{\mathrm{good}}} \overline{W}_q = \Ess\!\Bigl(\sum_{q \in \calT_{\mathrm{good}}} \Pi_{0,3}(\psi(F_q))\Bigr) = \Ess\!\Bigl(-\sum_{q \in \calT_{\mathrm{bad}}} \Pi_{0,3}(\psi(F_q))\Bigr) \subseteq Z_{\mathrm{bad}}.
  \]
\end{enumerate}
Since $U_{\mathrm{rem}} = Z_{\mathrm{bad}} + \bigoplus_{q \in \calT_{\mathrm{good}}} \overline{W}_q$, we conclude $U_{\mathrm{rem}} = Z_{\mathrm{bad}}$, proving~\eqref{eq:s0}.
\end{proof}

\begin{lemma}[Unit-Automorphism Pigeonhole On-Line Bounds]\label{lem:online}
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em, itemsep=2pt]
  \item For every extra on-line point $q \in \calA \setminus S$:
  \begin{equation}\label{eq:extra}
    d_q^U \le k\,\Delta(W_q) + (k+1)\Omega - k.
  \end{equation}
  \item For every target point $p_s \in \calA \cap S$:
  \begin{equation}\label{eq:target}
    d_{p_s}^U \le m + (k-1)\Delta(W_{p_s}) + k\Omega - (k-1).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $q = [\ell_q] \in \calA$, choose $M_q \in P$ with $P = \langle \ell_q, M_q \rangle$, set $H_q := \kk M_q \oplus U$, $y := \bar{y}_{M_q} \in \frakm_q$, and write $L_r = \alpha_r \ell_q + \beta_r M_q$ ($r = 1,\dots,k$). Let $K := K_q^{\mathrm{priv}} \subseteq U^*$, so $t := \dim K \ge d_q^U - \Omega$. By~\eqref{eq:priv} and~\eqref{eq:duality} (exact degrees $2, 3 \le 3$), for all $\xi \in K$ and all $\eta \in U^*$:
\begin{equation}\label{eq:onlinepair}
  \Lambda_q(\bar{\xi}\bar{\eta}) = \sum_{r=1}^k 2\alpha_r Q_r(\xi,\eta), \qquad \Lambda_q(y\bar{\xi}\bar{\eta}) = \sum_{r=1}^k 2\beta_r Q_r(\xi,\eta).
\end{equation}
First note that $\dim_{\kk}(\overline{K}) = t$ in $A_q$: if $\xi \in K$ satisfies $\bar{\xi} = 0$, then for every $r \in \{1,\dots,k\}$ and every $\eta \in U_r^*$, both $2\alpha_r Q_r(\xi,\eta) = 0$ and $2\beta_r Q_r(\xi,\eta) = 0$; since $(\alpha_r,\beta_r) \neq (0,0)$ and $Q_r$ is nondegenerate on $U_r$, $\pi_{U_r^*}(\xi) = 0$ for all $r$, hence $\xi = 0$.

(1) \emph{Case $q \in \calA \setminus S$:} If $t = 0$, then $d_q^U \le \Omega \le k\Delta(W_q) + (k+1)\Omega - k$ holds trivially since $\Delta(W_q) \ge 1$ (Lemma~\ref{lem:budget}(2)); assume therefore $t \ge 1$. Here $\beta_r \neq 0$ for all $r = 1,\dots,k$. Since $\sum_{r=1}^k \dim\pi_{U_r^*}(K) \ge \dim K = t$, choose $r_* \in \{1,\dots,k\}$ with $d_* := \dim\pi_{U_{r_*}^*}(K) \ge t/k$. Choose a $d_*$-dimensional subspace $L_*^* \subseteq U_{r_*}^*$ pairing nondegenerately with $\pi_{U_{r_*}^*}(K)$ under $Q_{r_*}$, so $(\xi,\eta) \mapsto 2\beta_{r_*} Q_{r_*}(\xi,\eta) = \Lambda_q(y\bar{\xi}\bar{\eta})$ has rank $d_*$ on $K \times L_*^*$. Define $\Phi_* : \frakm_q \to (L_*^*)^*$ by $\Phi_*(a)(\eta) := \Lambda_q(a\bar{\eta})$.
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
  \item On $y \cdot \overline{K} \subseteq \frakm_q$, $\Phi_*$ has rank $d_*$.
  \item Set $\lambda_* := \alpha_{r_*}/\beta_{r_*}$ and $u_* := 1 - \lambda_* y \in A_q^\times$ (a unit because $y \in \frakm_q$ is nilpotent). For every $\xi \in K$ and every $\eta \in L_*^* \subseteq U_{r_*}^*$, only the $r = r_*$ summand in~\eqref{eq:onlinepair} survives, so
  \[
    \Phi_*(u_* \bar{\xi})(\eta) = \Lambda_q(\bar{\xi}\bar{\eta}) - \lambda_* \Lambda_q(y\bar{\xi}\bar{\eta}) = 2(\alpha_{r_*} - \lambda_* \beta_{r_*}) Q_{r_*}(\xi,\eta) = 0.
  \]
  Hence $u_* \cdot \overline{K} \subseteq \ker(\Phi_*)$ (note $u_* \cdot \overline{K} \subseteq \frakm_q$ because $\frakm_q$ is an ideal). Since $u_* \in A_q^\times$ is a unit, $\dim(u_* \cdot \overline{K}) = \dim(\overline{K}) = t$.
\end{itemize}
By rank-nullity, $\len(W_q) = 1 + \dim(\frakm_q) \ge 1 + d_* + t \ge 1 + (1 + 1/k)t \ge 1 + (1 + 1/k)(d_q^U - \Omega)$. Multiplying by $k$ and subtracting $k d_q^U$ yields~\eqref{eq:extra}.

(2) \emph{Case $q = p_s \in \calA \cap S$:} Here $\beta_s = 0$ and $\beta_r \neq 0$ for all $r \neq s$. Letting $\pi_{\neq s} : U^* \to \bigoplus_{r \neq s} U_r^*$, we have $\ker(\pi_{\neq s}|_K) = K \cap U_s^*$ of dimension at most~$m$, so $\dim(\pi_{\neq s}(K)) \ge t - m$. By pigeonhole over the $k - 1 \ge 1$ blocks $r \neq s$, there exists $r_* \neq s$ with $d_* := \dim\pi_{U_{r_*}^*}(K) \ge (t - m)/(k-1)$. Running the identical unit argument with $L_*^* \subseteq U_{r_*}^*$ and $u_* := 1 - (\alpha_{r_*}/\beta_{r_*})y \in A_{p_s}^\times$ yields (trivially valid even if $t < m$, since $d_* \ge 0 > (t-m)/(k-1)$)
\[
  \len(W_{p_s}) \ge 1 + d_* + t \ge 1 + t + \frac{t - m}{k - 1} \ge 1 + (d_{p_s}^U - \Omega) + \frac{d_{p_s}^U - \Omega - m}{k - 1}.
\]
Multiplying by $k - 1$ and subtracting $(k-1)d_{p_s}^U$ yields~\eqref{eq:target}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

Fix $k \ge 2$ and $m > k^3 + 11k^2 + 12k$. By Proposition~\ref{prop:reduction}, to establish parts~(1)--(4) for all $d \ge 3$ it suffices to prove parts~(1)--(2) for $d = 3$ (and then prove part~(5) directly for all $d \ge 3$). Let $W = \bigsqcup_{q \in \calS_W} W_q$ be any $0$-dimensional scheme apolar to $F = F_{k,m}^{(3)}$ with $\len(W) \le k(m+2)$ and (without loss of generality) $F_q \neq 0$ for all $q \in \calS_W$.

\subsection{Step 1: Support-forcing (\texorpdfstring{$S \subseteq \calA$ and $H_U(F_{p_s}) \neq 0$}{S in A and H\_U(F\_\{p\_s\}) != 0})}

Suppose for contradiction that $|\calA \cap S| \le k - 1$. Partition $\calS_{\mathrm{big}} = (\calA \cap S) \sqcup (\calA \setminus S) \sqcup \calB_{\mathrm{big}}$. Since $k \ge 2$, we have $1 \le k$ and $2 \le k+1$, so by Lemmas~\ref{lem:offline} and~\ref{lem:online}, every $q \in \calS_{\mathrm{big}}$ satisfies
\[
  d_q^U \le \one_{q \in \calA \cap S}\, m + k\Delta(W_q) + (k+1)\Omega + 5.
\]
Using $|\calS_{\mathrm{big}}| \le D_{\mathrm{big}}$ and adding Lemma~\ref{lem:s0} yields
\begin{align*}
  km = \dim(U_{\mathrm{big}}) + \dim(U_{\mathrm{rem}}) &\le \sum_{q \in \calS_{\mathrm{big}}} d_q^U + \dim(U_{\mathrm{rem}})\\
  &\le (k-1)m + k D_{\mathrm{big}} + (k+1) D_{\mathrm{big}}\Omega + 5 D_{\mathrm{big}} + 2\Omega^2 + 5\Omega.
\end{align*}
Subtracting $(k-1)m$, grouping $5 D_{\mathrm{big}} + 5\Omega = 5(D_{\mathrm{big}} + \Omega) \le 10k$, and applying $D_{\mathrm{big}} + \Omega \le 2k$ (from~\eqref{eq:budget}), AM--GM ($D_{\mathrm{big}}\Omega \le k^2$), $\Omega^2 \le 4k^2$, and $D_{\mathrm{big}} \le 2k$, we obtain
\[
  m \le k(2k) + (k+1)k^2 + 5(2k) + 2(4k^2) = k^3 + 11k^2 + 10k,
\]
contradicting $m > k^3 + 11k^2 + 12k$. Hence $S \subseteq \calA \subseteq \Supp(W)$.

Furthermore, applying the exact same summation to $\calS_{\mathrm{big}} \setminus \{p_s\}$ (which contains $k-1$ points of $S$) and using the extra $+2k$ margin in $m > k^3 + 11k^2 + 12k$ gives
\[
  km \le d_{p_s}^U + (k-1)m + (k^3 + 11k^2 + 10k) \implies d_{p_s}^U \ge m - (k^3 + 11k^2 + 10k) > 2k \ge \Omega
\]
for every $s \in \{1,\dots,k\}$. Thus $\dim K_{p_s}^{\mathrm{priv}} \ge d_{p_s}^U - \Omega \ge 1$, so by~\eqref{eq:priv}, $H_U(F_{p_s}) \neq 0$ for every $s = 1,\dots,k$.

\subsection{Step 2: Exact cactus rank \texorpdfstring{$\crank(F) = k(m+2)$ and $\calA = S$}{cr(F) = k(m+2) and A = S}}

Choose $x \in P^*$ with $L_r(x) \neq 0$ for all $r = 1,\dots,k$, and split $\calA = S \sqcup \calA'$. By Lemma~\ref{lem:socle}(3):
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
  \item for each $p_s \in S$, $H_U(F_{p_s}) \neq 0 \implies \rank(H_U(F_{p_s})(x)) \le \len(W_{p_s}) - 2$;
  \item for each $q \in \calA'$, $\rank(H_U(F_q)(x)) \le \len(W_q) - 1$ (being $\le \len(W_q) - 2$ if $H_U(F_q) \neq 0$, and $0 \le \len(W_q) - 1$ if $H_U(F_q) = 0$);
  \item for each $q \in \calB$, $\rank(H_U(F_q)(x)) \le \len(W_q)$.
\end{itemize}
Summing gives
\begin{align}
  km = \rank\bigl(H_U(F)(x)\bigr) &\le \sum_{s=1}^k \rank\bigl(H_U(F_{p_s})(x)\bigr) + \sum_{q \in \calA'} \rank\bigl(H_U(F_q)(x)\bigr) + \sum_{q \in \calB} \rank\bigl(H_U(F_q)(x)\bigr) \notag\\
  &\le \sum_{s=1}^k \bigl(\len(W_{p_s}) - 2\bigr) + \sum_{q \in \calA'} \bigl(\len(W_q) - 1\bigr) + \sum_{q \in \calB} \len(W_q) \notag\\
  &= \len(W) - 2k - |\calA'|. \label{eq:rankadd}
\end{align}
Thus $\len(W) \ge k(m+2) + |\calA'| \ge k(m+2)$. Combined with $\len(Z) = k(m+2)$ (Lemma~\ref{lem:Z}), this proves $\crank(F) = k(m+2)$, forces $\calA' = \emptyset$ (so $\calA = S$), and forces equality throughout~\eqref{eq:rankadd} for every minimal apolar scheme~$W$.

\subsection{Step 3: Elimination of off-line components (\texorpdfstring{$\calB = \emptyset$}{B = empty})}

Fix $x \in P^*$ with $L_r(x) \neq 0$ for all $r = 1,\dots,k$. Equality throughout~\eqref{eq:rankadd} forces:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item For every $q \in \calB$, $\len(W_q) = \rank(H_U(F_q)(x)) \le d_q^U \le \len(W_q)$ (since $H_U(F_q)(x) \in \Sym^2(W_q^U)$), so $\Delta(W_q) = 0$ and $\im(H_U(F_q)(x)) = W_q^U$.
  \item For every $s \in \{1,\dots,k\}$, $r_s := \rank(H_U(F_{p_s})(x)) = \len(W_{p_s}) - 2 = \dim(\frakm_{p_s}) - 1$.
  \item Setting $V_{p_s}(x) := \im(H_U(F_{p_s})(x)) \subseteq U$, the subspaces $V_{p_s}(x)$ ($1 \le s \le k$) and $W_q^U$ ($q \in \calB$) sum to $\im(H_U(F)(x)) = U$ and have dimensions summing to $km = \dim U$, hence form an internal direct sum:
  \begin{equation}\label{eq:directsum}
    U = \bigoplus_{s=1}^k V_{p_s}(x) \;\oplus\; \bigoplus_{q \in \calB} W_q^U.
  \end{equation}
\end{enumerate}

Examine each $p_s \in S$, recalling the complementary choice $P = \langle L_s, M_{p_s} \rangle$ and $H_{p_s} = \kk M_{p_s} \oplus U$ from Lemma~\ref{lem:socle}(3). Rescaling $x$ so that $L_s(x) = 1$ and writing $\lambda := M_{p_s}(x)$, let $B_\lambda(a,b) := \Lambda_{p_s}((1 + \lambda\bar{y}_{M_{p_s}})ab)$ on $\frakm_{p_s} \times \frakm_{p_s}$. Since $\soc(A_{p_s}) \subseteq \ker(B_\lambda|_{\frakm_{p_s}})$ has dimension $\ge 1$, while $B_\lambda|_{\overline{U^*} \times \overline{U^*}}$ already has rank $r_s = \dim(\frakm_{p_s}) - 1$, we obtain simultaneously:
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
  \item $\dim\soc(A_{p_s}) = 1$ (so $A_{p_s}$ is local Gorenstein);
  \item $\ker(B_\lambda|_{\frakm_{p_s}}) = \soc(A_{p_s})$ (independent of $\lambda \in \kk$ by Lemma~\ref{lem:socle}(2));
  \item $\overline{U^*} + \soc(A_{p_s}) = \frakm_{p_s}$ (because the image of $\overline{U^*}$ in $\frakm_{p_s}/\soc(A_{p_s})$ has dimension $\ge r_s = \dim(\frakm_{p_s}/\soc(A_{p_s}))$).
\end{itemize}

Now let $\xi \in V_{p_s}(x)^\perp \subseteq U^*$. Then $B_\lambda(\bar{\xi},\bar{\eta}) = H_U(F_{p_s})(x)(\xi,\eta) = 0$ for all $\eta \in U^*$. Since $\frakm_{p_s} = \overline{U^*} + \soc(A_{p_s})$ and $\soc(A_{p_s}) \subseteq \ker(B_\lambda|_{\frakm_{p_s}})$, we get $B_\lambda(\bar{\xi},b) = 0$ for all $b \in \frakm_{p_s}$, i.e.\ $\bar{\xi} \in \ker(B_\lambda|_{\frakm_{p_s}}) = \soc(A_{p_s})$. Consequently $\bar{\xi}\cdot\frakm_{p_s} = 0$, so by~\eqref{eq:duality} (degree $3 \le 3$), $(\xi\eta_1\eta_2) \circ \Pi_{0,3}(F_{p_s}) = \Lambda_{p_s}(\bar{\xi}\bar{\eta}_1\bar{\eta}_2) = 0$ for all $\eta_1,\eta_2 \in U^*$, proving $\Ess(\Pi_{0,3}(F_{p_s})) \subseteq V_{p_s}(x)$ for every $s = 1,\dots,k$.

On the other hand, every $q \in \calB$ has $\Delta(W_q) = 0$, so $\pi_U|_{E_q} : E_q \xrightarrow{\sim} W_q^U$ is an isomorphism and hence $\Ess(\Pi_{0,3}(F_q)) = W_q^U$. By the direct sum~\eqref{eq:directsum} and $\sum_{q \in \calB}\Pi_{0,3}(F_q) = -\sum_{s=1}^k \Pi_{0,3}(F_{p_s})$,
\[
  \bigoplus_{q \in \calB} W_q^U = \Ess\!\Bigl(\sum_{q \in \calB} \Pi_{0,3}(F_q)\Bigr) = \Ess\!\Bigl(\sum_{s=1}^k \Pi_{0,3}(F_{p_s})\Bigr) \subseteq \bigoplus_{s=1}^k V_{p_s}(x).
\]
By~\eqref{eq:directsum}, these two subspaces intersect trivially, forcing $W_q^U = 0$ for all $q \in \calB$---hence $\len(W_q) = d_q^U = 0$, so $\calB = \emptyset$ and $\Supp(W) = S = \{p_1,\dots,p_k\}$.

\subsection{Step 4: Exact block decomposition and local Artinian Hilbert function \texorpdfstring{$(1,m,1)$}{(1,m,1)}}

Now $\Supp(W) = S$ and $U = \bigoplus_{s=1}^k V_{p_s}$ (writing $V_{p_s} := V_{p_s}(x)$). For every $\xi \in V_{p_s}^\perp \subseteq U^*$, we already showed $\bar{\xi} \in \soc(A_{p_s})$, so $\bar{\xi}\bar{\eta} = 0$ and $\bar{y}_{M_{p_s}}\bar{\xi}\bar{\eta} = 0$ for all $\eta \in U^*$. Hence $H_U(F_{p_s})(x')(\xi,\eta) = 0$ for \emph{all} $x' \in P^*$ and all $\eta \in U^*$, i.e.\ $H_U(F_{p_s})(x') \in \Sym^2(V_{p_s})$ acts intrinsically as a symmetric bilinear form on $V_{p_s}^* \cong U^*/V_{p_s}^\perp$ (equivalently a symmetric linear map $V_{p_s}^* \to V_{p_s}$), denoted $H_U(F_{p_s})|_{V_{p_s}}$. Thus the pencil $H_U(F) = \bigoplus_{s=1}^k H_U(F_{p_s})|_{V_{p_s}}$ is block-diagonal on $U = \bigoplus_{s=1}^k V_{p_s}$.

For each $s$, $\frakm_{p_s} = \overline{U^*} + \soc(A_{p_s})$ and Lemma~\ref{lem:socle}(2) imply that for every $\lambda \in \kk$,
\[
  \rank\bigl(H_U(F_{p_s})(L_s = 1, M_{p_s} = \lambda)|_{V_{p_s}}\bigr) = \rank\bigl(B_\lambda|_{\overline{U^*} \times \overline{U^*}}\bigr) = \rank\bigl(B_\lambda|_{\frakm_{p_s} \times \frakm_{p_s}}\bigr) = r_s = \dim V_{p_s}.
\]
Hence the homogeneous degree-$r_s$ polynomial $\det(H_U(F_{p_s})|_{V_{p_s}}) \in \kk[X_0, X_1]_{r_s}$ has no roots outside $L_s = 0$, and is therefore a nonzero scalar multiple of $L_s^{r_s}$. Changing basis between $U = \bigoplus_{s=1}^k U_s$ and $U = \bigoplus_{s=1}^k V_{p_s}$ via $C \in \GL(U)$ introduces a nonzero constant $c_0 = (\det C)^2 \in \kk^\times$ in the determinant identity
\[
  \prod_{s=1}^k \det\!\bigl(H_U(F_{p_s})|_{V_{p_s}}\bigr) = c_0 \det\!\bigl(H_U(F)\bigr) = c_0\, 2^{km} \prod_{s=1}^k L_s^m.
\]
By unique factorization in $\kk[X_0, X_1]$, we obtain $r_s = m$ and $\len(W_{p_s}) = m+2$ for every $s = 1,\dots,k$.

Now fix any $s \in \{1,\dots,k\}$ and choose a nonzero functional $x_s \in P^*$ with $L_s(x_s) = 0$ (so $L_r(x_s) \neq 0$ for all $r \neq s$). For every $r \neq s$, the rank invariance above gives $\rank(H_U(F_{p_r})|_{V_{p_r}}(x_s)) = r_r = m = \dim V_{p_r}$, so its image as a map $U^* \to U$ is all of $V_{p_r}$. On the other hand, $H_U(F)(x_s) = \bigoplus_{r \neq s} 2 L_r(x_s) Q_r$ has exact rank $(k-1)m$ and exact image $\bigoplus_{r \neq s} U_r \subseteq U$. By rank additivity across the $k$ direct-sum blocks of $U = \bigoplus_{r=1}^k V_{p_r}$,
\[
  (k-1)m = \rank\bigl(H_U(F)(x_s)\bigr) = \rank\bigl(H_U(F_{p_s})|_{V_{p_s}}(x_s)\bigr) + \sum_{r \neq s} m,
\]
forcing $\rank(H_U(F_{p_s})|_{V_{p_s}}(x_s)) = 0$, i.e.\ $H_U(F_{p_s})(x_s) = 0$ identically. Consequently, viewing $H_U(F)(x_s)$ as a symmetric map $U^* \to U$, we obtain for every $s \in \{1,\dots,k\}$:
\[
  \bigoplus_{r \neq s} V_{p_r} = \im\bigl(H_U(F)(x_s)\bigr) = \bigoplus_{r \neq s} U_r.
\]
Fixing any $t \in \{1,\dots,k\}$ and intersecting these identities over all $s \in \{1,\dots,k\} \setminus \{t\}$ (valid for all $k \ge 2$, including $k=2$ where there is a single index $s \neq t$) yields
\[
  V_{p_t} = \bigcap_{s \neq t} \Bigl(\bigoplus_{r \neq s} V_{p_r}\Bigr) = \bigcap_{s \neq t} \Bigl(\bigoplus_{r \neq s} U_r\Bigr) = U_t.
\]
Projecting $H_U(F)(x') = \bigoplus_{r=1}^k 2L_r(x') Q_r$ onto the common direct summand $V_{p_t} = U_t$ immediately gives $H_U(F_{p_t}) = 2 L_t Q_t$ for every $t = 1,\dots,k$.

Finally, in $A_{p_s}$ ($\dim A_{p_s} = m+2$, $\dim\frakm_{p_s} = m+1$, $\dim\soc(A_{p_s}) = 1$), the pairing $B_0$ on $\overline{U_s^*} \times \overline{U_s^*}$ has full rank $m = \dim(\frakm_{p_s}/\soc(A_{p_s}))$, so $\frakm_{p_s} = \overline{U_s^*} \oplus \soc(A_{p_s})$. Because $\Ess(\Pi_{0,3}(F_{p_r})) \subseteq U_r$ lie in pairwise disjoint summands of $U = \bigoplus_{r=1}^k U_r$, $\sum_{r=1}^k \Pi_{0,3}(F_{p_r}) = 0$ forces $\Pi_{0,3}(F_{p_s}) = 0$, i.e.\ $\Lambda_{p_s}(\overline{U_s^*}^3) = 0$. For any $a \in \overline{U_s^*}^2 \subseteq \frakm_{p_s}$, write $a = \bar{\xi}_0 + z_0$ ($\xi_0 \in U_s^*$, $z_0 \in \soc(A_{p_s})$); then for every $\eta \in U_s^*$, $2 Q_s(\xi_0,\eta) = \Lambda_{p_s}(\bar{\xi}_0\bar{\eta}) = \Lambda_{p_s}(a\bar{\eta}) \in \Lambda_{p_s}(\overline{U_s^*}^3) = 0$, forcing $\xi_0 = 0$ and thus $\overline{U_s^*}^2 \subseteq \soc(A_{p_s})$. Since $\Lambda_{p_s}(\overline{U_s^*}^2) \neq 0$ (as $Q_s \neq 0$) and $\dim\soc(A_{p_s}) = 1$, we get $\overline{U_s^*}^2 = \soc(A_{p_s})$. Since $\frakm_{p_s} = \overline{U_s^*} \oplus \soc(A_{p_s})$ and $\soc(A_{p_s}) \cdot \frakm_{p_s} = 0$, it follows that $\frakm_{p_s}^2 = \soc(A_{p_s})$ and $\frakm_{p_s}^3 = 0$, so the local Artinian Hilbert function $\bigl(\dim(\frakm_{p_s}^t/\frakm_{p_s}^{t+1})\bigr)_{t \ge 0}$ is $(1,m,1)$. This completes the proof of parts~(1)--(4) of Theorem~\ref{thm:main} for all $d \ge 3$.

\subsection{Step 5: Proof of part~(5) --- strict uniqueness at \texorpdfstring{$(3,2)$}{(3,2)} versus moduli for \texorpdfstring{$k \ge d+1$}{k >= d+1}}

\paragraph{Strict uniqueness at $(d,k) = (3,2)$.}
Take $M_{p_1} = L_2$ and $M_{p_2} = L_1$. For each $s \in \{1,2\}$, since $\frakm_{p_s} = \overline{U_s^*} \oplus \soc(A_{p_s})$, write $\bar{y}_{M_{p_s}} = \bar{\xi}_s + z_s$ ($\xi_s \in U_s^*$, $z_s \in \soc(A_{p_s})$). Because $\frakm_{p_s}^3 = 0$ and $\soc(A_{p_s}) \cdot \frakm_{p_s} = 0$, for every $\eta \in U^*$ we have $(y_{M_{p_s}}^2\eta) \circ F_{p_s} = \Lambda_{p_s}(\bar{y}_{M_{p_s}}^2 \bar{\eta}) = 0$, which rules out any $L_2^2 U$ term in $\Pi_{2,1}(F_{p_1})$ and any $L_1^2 U$ term in $\Pi_{2,1}(F_{p_2})$. Moreover, $\Lambda_{p_s}(\bar{y}_{M_{p_s}}\bar{\eta}) = \Lambda_{p_s}(\bar{\xi}_s\bar{\eta}) = 2Q_s(\xi_s,\eta)$ vanishes for $\eta \in U_s^\perp$, while the functional $\eta \mapsto \Lambda_{p_s}(\bar{\eta})$ defines a vector $v_s \in U$ contributing $\frac{1}{2} L_s^2 v_s$ to $\Pi_{2,1}(F_{p_s})$ (since $(y_0^2 \eta) \circ (\frac{1}{2} L_s^2 v_s) = \eta(v_s) = \Lambda_{p_s}(\bar{\eta})$ under~\eqref{eq:duality}). Thus $\Pi_{2,1}(F_{p_1}) = L_1 L_2 u_1 + \frac{1}{2} L_1^2 v_1$ ($u_1 \in U_1$) and $\Pi_{2,1}(F_{p_2}) = L_1 L_2 u_2 + \frac{1}{2} L_2^2 v_2$ ($u_2 \in U_2$). Because $\Pi_{2,1}(F_{p_1}) + \Pi_{2,1}(F_{p_2}) = \Pi_{2,1}(F) = 0$ and $L_1^2, L_1 L_2, L_2^2$ are linearly independent in $\Sym^2(P)$, we obtain $v_1 = v_2 = 0$ and $u_1 + u_2 = 0$; since $U_1 \cap U_2 = \{0\}$, $u_1 = u_2 = 0$ and hence $\xi_1 = \xi_2 = 0$.

Consequently $\bar{y}_{M_{p_s}} = z_s \in \soc(A_{p_s})$, whence $\bar{y}_{M_{p_s}}^2 = z_s^2 = 0$ and $\bar{y}_{M_{p_s}}^3 = 0$, so $\Pi_{3,0}(F_{p_1}) = c_1 L_1^3 + d_1 L_1^2 L_2$ and $\Pi_{3,0}(F_{p_2}) = c_2 L_2^3 + d_2 L_2^2 L_1$. Because $L_1^3, L_1^2 L_2, L_1 L_2^2, L_2^3$ are linearly independent in $\Sym^3(P)$ and $\Pi_{3,0}(F_{p_1}) + \Pi_{3,0}(F_{p_2}) = 0$, we get $c_1 = d_1 = c_2 = d_2 = 0$, so $z_1 = z_2 = 0$ (since $\Lambda_{p_s}$ is nonvanishing on $\soc(A_{p_s})$ as $\frakm_{p_s}^2 = \soc(A_{p_s})$ and $Q_s \neq 0$). Also $\Lambda_{p_s}(\bar{\eta}) = 0$ for all $\eta \in U_s^\perp$ (as $v_s = 0$) and $\bar{\eta} \in \soc(A_{p_s})$ (Step~3), forcing $\bar{\eta} = 0$ in $A_{p_s}$ for all $\eta \in U_s^\perp$. Finally, since $\overline{U_s^*}^2 = \soc(A_{p_s})$ is $1$-dimensional and $\Lambda_{p_s}|_{\soc(A_{p_s})} \neq 0$, every $g \in \Sym^2(U_s^*)$ with $\Lambda_{p_s}(\bar{g}) = 0$ satisfies $\bar{g} \in \soc(A_{p_s}) \cap \ker(\Lambda_{p_s}) = \{0\}$; in particular $\overline{V_{s,i} V_{s,j}} = 0$ ($i < j$) and $\overline{V_{s,i}^2 - V_{s,1}^2} = 0$ ($2 \le i \le m$), while $\frakm_{p_s}^3 = 0$ gives $\overline{V_{s,1}^3} = 0$. Together with $\bar{y}_{M_{p_s}} = 0$ (which forces $\mu_s \in I(W_{p_s})$, as $y_{M_{p_s}} \in P^*$ annihilates $L_s$ and is therefore a nonzero scalar multiple of $\mu_s$) and $\overline{U_s^\perp} = 0$, this yields $I(Z_s) \subseteq I(W_{p_s})$; since both ideals are saturated of equal length $m+2$, $I(W_{p_s}) = I(Z_s)$ for $s = 1,2$, i.e.\ $W = Z$ uniquely.

\paragraph{Positive-dimensional affine moduli family for all $d \ge 3$ and $k \ge d+1$.}
Because $\dim\Sym^{d-1}(P) = d < k$, the syzygy space
\[
  \calK_d := \Bigl\{\mathbf{w} = (w_1,\dots,w_k) \in U^k : \sum_{r=1}^k L_r^{d-1} w_r = 0 \text{ in } \Sym^{d-1}(P) \otimes U\Bigr\}
\]
has dimension $(k-d)\dim U = (k-d)km > 0$. Fix once and for all, for each $r \in \{1,\dots,k\}$, a functional $N_r \in P^*$ with $N_r \circ L_r = 1$. For each $\mathbf{w} = (w_1,\dots,w_k) \in \calK_d$ and each $r \in \{1,\dots,k\}$, define the affine local ideal $J_r(\mathbf{w}) \subset \kk[\mu_r, U^*]$ by
\begin{multline*}
  J_r(\mathbf{w}) := \Bigl(\mu_r,\; \bigl\{v - \tfrac{d-1}{2}v(w_r)\,V_{r,1}^2 : v \in U_r^\perp\bigr\},\\
  \{V_{r,i} V_{r,j} : 1 \le i < j \le m\},\; \{V_{r,i}^2 - V_{r,1}^2 : 2 \le i \le m\},\; V_{r,1}^3\Bigr).
\end{multline*}
Let $W_{p_r}(\mathbf{w}) \subset \PP(V)$ be the local $0$-dimensional scheme at $p_r = [L_r]$ whose saturated homogeneous ideal $I(W_{p_r}(\mathbf{w})) \subset \calR$ is the homogenization of $J_r(\mathbf{w})$ with respect to $N_r$. The surjective $\kk$-algebra homomorphism $\kk[\mu_r, U^*] \twoheadrightarrow A_r$ sending $\mu_r \mapsto 0$, $V_{r,i} \mapsto \bar{V}_{r,i}$, and $v \mapsto \frac{d-1}{2} v(w_r)\overline{V_{r,1}^2}$ ($v \in U_r^\perp$) has exact kernel $J_r(\mathbf{w})$, so $\kk[\mu_r, U^*]/J_r(\mathbf{w}) \cong A_r$ is local Gorenstein of exact length $m+2$ and local Artinian Hilbert function $(1,m,1)$ (with socle $\kk\,\overline{V_{r,1}^2}$). Moreover, every generator of $J_r(\mathbf{w})$ annihilates $f_r := Q_r + (d-1)w_r \in \kk[U]_{\le 2}$ identically as a polynomial (specifically, $(v - \frac{d-1}{2}v(w_r) V_{r,1}^2) \circ f_r = (d-1)v(w_r) - \frac{d-1}{2}v(w_r)\cdot 2 = 0$ for all $v \in U_r^\perp$), so the entire ideal $J_r(\mathbf{w})$ annihilates $f_r$. Hence for every $H = \sum_{a=0}^d N_r^{d-a} H_a \in I(W_{p_r}(\mathbf{w}))_d$ (so $g := H|_{N_r=1} \in J_r(\mathbf{w})$),
\[
  H \circ \bigl(L_r^{d-2} Q_r + L_r^{d-1} w_r\bigr) = (d-2)!\, H_2 \circ Q_r + (d-1)!\, H_1 \circ w_r = (d-2)!\,\bigl(g(\partial) \circ f_r\bigr)(0) = 0,
\]
proving $F_{p_r}(\mathbf{w}) := L_r^{d-2} Q_r + L_r^{d-1} w_r \in I(W_{p_r}(\mathbf{w}))_d^\perp$. Since $\sum_{r=1}^k F_{p_r}(\mathbf{w}) = F_{k,m}^{(d)}$, the disjoint union $W(\mathbf{w}) := \bigsqcup_{r=1}^k W_{p_r}(\mathbf{w})$ is a minimal apolar scheme of $F_{k,m}^{(d)}$ of exact length $k(m+2)$.

Finally, for any $\mathbf{w}, \mathbf{w}' \in \calK_d$, if $W(\mathbf{w}) = W(\mathbf{w}')$, then $J_r(\mathbf{w}) = J_r(\mathbf{w}')$ for every $r$, forcing $\frac{d-1}{2} v(w_r - w'_r) V_{r,1}^2 \in J_r(\mathbf{w})$ for all $v \in U_r^\perp$; since $V_{r,1}^2 \notin J_r(\mathbf{w})$, we get $v(w_r - w'_r) = 0$ for all $v \in U_r^\perp$, i.e.\ $w_r - w'_r \in U_r$ for every $r = 1,\dots,k$. Because $U = \bigoplus_{r=1}^k U_r$, $\sum_{r=1}^k L_r^{d-1}(w_r - w'_r) = 0$ with $w_r - w'_r \in U_r$ forces $w_r = w'_r$ for all $r$. Hence $\mathbf{w} \mapsto W(\mathbf{w})$ is injective on all of $\calK_d$, producing a $(k-d)km$-dimensional affine family of pairwise distinct minimal apolar schemes of $F_{k,m}^{(d)}$. This completes the proof of Theorem~\ref{thm:main}. \qed

\needspace{7\baselineskip}
\section{Sharpness Theorems: Degree Threshold \texorpdfstring{$d \le 2$}{d <= 2} and \texorpdfstring{$m = 2$}{m = 2} Collapse}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:d2}]
Let $F \in \calS_d \setminus \{0\}$.
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item If $d = 1$, then $F = L \in V \setminus \{0\}$ has unique minimal apolar scheme $W = \{[L]\}$ of length~$1$, with $\HF_W(0) = 1 = \len(W)$, so $\reg(W) = 0 = d-1$.
  \item If $d = 2$, let $r := \rank(F) \ge 1$. Choosing coordinates so that $F = \sum_{i=1}^r X_i^2$, the $r$ reduced coordinate points $\{[X_1],\dots,[X_r]\}$ form a $0$-dimensional scheme of length~$r$ apolar to $F$, so $\crank(F) \le r$. Conversely, for any $0$-dimensional scheme $W$ apolar to $F$, $I(W)_1 \subseteq \Ann(F)_1$ implies
  \[
    \len(W) \ge \HF_W(1) = \dim_{\kk}(\calR/I(W))_1 \ge \dim_{\kk}(\calR/\Ann(F))_1 = r.
  \]
  Hence $\crank(F) = r$, and every minimal apolar scheme $W$ satisfies $\HF_W(1) = r = \len(W)$, proving $\reg(W) \le 1 = d-1 < d$. \qedhere
\end{itemize}
\end{proof}

Before proving Theorem~\ref{thm:m2}, Figure~\ref{fig:thresholds} maps the exact $(k,m)$ threshold landscape for cubic forms $F_{k,m}^{(3)}$ alongside the certified minimal irregular cubic cactus-rank interval $[8, 2315]$, while Figure~\ref{fig:m2-collapse} illustrates the $4$-point collinear collapse at $m=2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\sffamily]

\node[font=\sffamily\bfseries\footnotesize] at (3.20, 5.15)
  {(A)\; Cubic family $F_{k,m}^{(3)}$ in the $(k,m)$ plane};

\begin{axis}[
  at={(0.20cm, 0.35cm)},
  width=7.1cm,
  height=5.8cm,
  xmin=1.4, xmax=9.4,
  ymin=0.90, ymax=15000,
  ymode=log,
  xtick={2,3,4,5,6,7,8,9},
  ytick={2,10,100,1000,10000},
  yticklabels={$2$,$10$,$10^2$,$10^3$,$10^4$},
  xlabel={Number of collinear points $k$},
  ylabel={Block rank $m$ (log scale)},
  label style={font=\sffamily\scriptsize},
  tick label style={font=\sffamily\scriptsize},
  axis lines=left,
  clip=true,
  grid=major,
  grid style={black!8}
]
  \addplot[draw=none, fill=priorgreenfill, fill opacity=0.85]
    coordinates {(1.4,0.90) (4.5,0.90) (4.5,15000) (1.4,15000)} -- cycle;

  \addplot[draw=none, fill=opengreyfill, fill opacity=0.72]
    coordinates {(4.5,2.5) (5,2.5) (6,2.5) (7,2.5) (8,2.5) (9,2.5) (9.4,2.5)
                 (9.4,1914) (9,1728) (8,1312) (7,966) (6,684) (5,460) (4.5,368)} -- cycle;

  \addplot[draw=none, fill=newgreenfill, fill opacity=0.70]
    coordinates {(4.5,1.65) (9.4,1.65) (9.4,2.40) (4.5,2.40)} -- cycle;

  \addplot[draw=none, fill=newredfill, fill opacity=0.58]
    coordinates {(4.5,368) (5,460) (6,684) (7,966) (8,1312) (9,1728) (9.4,1914)
                 (9.4,15000) (4.5,15000)} -- cycle;
  \addplot[draw=none, pattern=north east lines, pattern color=newred!35]
    coordinates {(4.5,368) (5,460) (6,684) (7,966) (8,1312) (9,1728) (9.4,1914)
                 (9.4,15000) (4.5,15000)} -- cycle;

  \addplot[thick, color=newred, domain=4.5:9.4, samples=30] {x^3 + 11*x^2 + 12*x};

  \draw[priorgreen!80!black, dashed, line width=0.9pt] (axis cs:4.5,0.90) -- (axis cs:4.5,15000);

  \addplot[only marks, mark=*, mark size=2.3pt, color=newgreen]
    coordinates {(5,2) (6,2) (7,2) (8,2) (9,2)};
  \addplot[only marks, mark=square*, mark size=2.8pt, color=newred]
    coordinates {(5,461)};
  \addplot[only marks, mark=diamond*, mark size=3.0pt, color=accentamber]
    coordinates {(5,3)};

  \node[font=\sffamily\scriptsize, text=priorgreen!85!black, align=center] at (axis cs:2.95, 75)
    {$k \le 4$: $Z$ is\\ $3$-regular\\ (unique $k{=}2$,\\ $m{>}76$)};
  \node[font=\sffamily\bfseries\scriptsize, text=newred!90!black, align=center, fill=white, fill opacity=0.88, text opacity=1, rounded corners=2pt, inner sep=2.5pt]
    at (axis cs:6.95, 5600) {Proved non-$3$-regular\\ (Thm.~\ref{thm:main})};
  \node[font=\sffamily\scriptsize\bfseries, text=newred!90!black, anchor=west] at (axis cs:5.25, 430) {$(5,461)$};
  \node[font=\sffamily\scriptsize, text=opengrey, align=center] at (axis cs:7.05, 85)
    {Open gap (?)\\ $3 \le m \le k^3{+}11k^2{+}12k$};
  \node[font=\sffamily\scriptsize, text=accentamber!90!black, anchor=west] at (axis cs:5.25, 3.6) {Conj.~\ref{conj:m3}: $(5,3)$};
  \node[font=\sffamily\bfseries\tiny, text=newgreen!85!black, align=center, fill=white, fill opacity=0.88, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt]
    at (axis cs:7.75, 13.5) {$m{=}2$: $3$-reg.\ scheme\\ (Thm.~\ref{thm:m2})};
  \draw[-{Stealth[length=3.8pt]}, newgreen!85!black, line width=0.8pt] (axis cs:8.55, 7.2) -- (axis cs:8.55, 2.42);
\end{axis}

\node[font=\sffamily\bfseries\footnotesize] at (11.15, 5.15)
  {(B)\; Smallest non-$3$-regular cubic $\crank(F)$};

\begin{axis}[
  at={(8.30cm, 0.35cm)},
  width=6.95cm,
  height=5.8cm,
  xmin=0.8, xmax=6500,
  xmode=log,
  ymin=0, ymax=4.2,
  xtick={1,7,25,100,2315},
  xticklabels={$1$,$7$,$25$,$10^2$,$2315$},
  ytick=\empty,
  xlabel={Cactus rank $\crank(F)$ of a cubic form $F \in \calS_3$ (log scale)},
  label style={font=\sffamily\scriptsize},
  tick label style={font=\sffamily\scriptsize},
  axis x line=bottom,
  axis y line=none,
  clip=false
]
  \fill[priorgreenfill, draw=priorgreen, line width=1.0pt]
    (axis cs:1, 1.70) rectangle (axis cs:7.5, 2.35);
  \fill[opengreyfill, draw=opengrey, dashed, line width=0.9pt]
    (axis cs:7.5, 1.70) rectangle (axis cs:2315, 2.35);
  \fill[newredfill, draw=newred, line width=1.1pt]
    (axis cs:2315, 1.70) rectangle (axis cs:6200, 2.35);
  \fill[pattern=north east lines, pattern color=newred!40]
    (axis cs:2315, 1.70) rectangle (axis cs:6200, 2.35);

  \draw[priorgreen!90!black, line width=1.2pt] (axis cs:7, 1.50) -- (axis cs:7, 2.55);
  \node[font=\sffamily\scriptsize, text=priorgreen!85!black, align=center] at (axis cs:2.0, 3.30)
    {$\le 7$: always\\ $3$-regular\\ (BOT Prop.~5.12)};
  \draw[-{Stealth[length=4pt]}, priorgreen!85!black] (axis cs:2.2, 2.72) -- (axis cs:2.4, 2.40);

  \addplot[only marks, mark=diamond*, mark size=3.3pt, color=accentamber]
    coordinates {(25, 2.02)};
  \node[font=\sffamily\scriptsize, text=accentamber!90!black, align=center] at (axis cs:18, 0.78)
    {Candidate $F_{5,3}^{(3)}$\\ ($17$ vars, $\crank \le 25$)};
  \draw[-{Stealth[length=4pt]}, accentamber!90!black] (axis cs:22, 1.25) -- (axis cs:25, 1.78);

  \node[font=\sffamily\bfseries\scriptsize, text=opengrey, align=center] at (axis cs:190, 3.25)
    {Certified open window\\ $[8,\, 2315]$};
  \draw[opengrey, decorate, decoration={brace, amplitude=4pt}]
    (axis cs:8, 2.48) -- (axis cs:2315, 2.48);

  \addplot[only marks, mark=square*, mark size=3.2pt, color=newred]
    coordinates {(2315, 2.02)};
  \node[font=\sffamily\bfseries\scriptsize, text=newred!90!black, align=center] at (axis cs:2400, 0.78)
    {Certified: $F_{5,461}^{(3)}$\\ $\crank = 2315$, $\reg(Z) = 4$};
  \draw[-{Stealth[length=4pt]}, newred!90!black] (axis cs:2315, 1.25) -- (axis cs:2315, 1.78);
\end{axis}

\end{tikzpicture}
\caption{Quantitative sharpness and frontier diagrams for cubic forms ($d = 3$). \textbf{(A)} In the $(k,m)$ plane for $F_{k,m}^{(3)}$, Theorem~\ref{thm:main} certifies universal non-$3$-regularity above $m = k^3 + 11k^2 + 12k$ (bold red), while Theorem~\ref{thm:m2} yields a $3$-regular length-$4k$ collapse along $m = 2$ for every $k \ge 5$ (bold green); the candidate $F_{5,3}^{(3)}$ sits at the corner $(5,3)$ of the remaining open gap. \textbf{(B)} Combining \cite[Proposition~5.12]{BOT24} ($\crank \le 7$) with Theorem~\ref{thm:main} at $(k,m) = (5,461)$ places the smallest cactus rank of a cubic form admitting a non-$3$-regular minimal apolar scheme inside $[8, 2315]$.}
\label{fig:thresholds}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\sffamily, scale=0.95]
  \draw[newred!65, rounded corners=5pt, fill=priorredfill, fill opacity=0.45] (0.0, 0.15) rectangle (6.65, 4.35);
  \node[font=\sffamily\bfseries\scriptsize, text=newred!90!black, align=center] at (3.32, 3.92)
    {Natural scheme $Z$ on $k \ge 5$ points\\[-1pt] ($\reg(Z) = k{-}1 > 3$, not $3$-regular)};
  \draw[line width=1.4pt, accentblue] (0.45, 1.60) -- (4.52, 1.60);
  \draw[line width=1.4pt, accentblue] (5.38, 1.60) -- (6.20, 1.60);
  \foreach \x/\lbl in {0.85/p_1, 1.67/p_2, 2.49/p_3, 3.31/p_4, 4.13/p_5, 5.82/p_k}{
    \fill[newredfill, draw=newred, line width=0.8pt] (\x, 2.40) ellipse (0.26cm and 0.60cm);
    \fill[newred] (\x, 1.60) circle (2.4pt);
    \node[below=2pt, font=\sffamily\scriptsize, text=newred!90!black] at (\x, 1.55) {$\lbl$};
  }
  \node[font=\sffamily\small\bfseries, text=accentblue] at (4.95, 1.60) {$\cdots$};
  \node[font=\sffamily\small, text=newred!75!black] at (4.95, 2.40) {$\cdots$};
  \node[font=\sffamily\scriptsize, text=black!82, align=center] at (3.32, 0.66)
    {Each $Z_r$ has $\len = 4$ (quadric $U_{r,1}^2{+}U_{r,2}^2$);\\ total $\len(Z) = 4k$, $\HF_Z(3) = 3k{+}4 < 4k$.};

  \draw[-{Stealth[length=6.5pt, width=5.5pt]}, line width=1.4pt, color=newgreen!85!black]
    (6.85, 2.25) -- (8.15, 2.25);
  \node[above=3pt, font=\sffamily\scriptsize\bfseries, text=newgreen!85!black, align=center] at (7.50, 2.30)
    {Lagrange\\ rank-$1$ fold\\ ($m=2$)};

  \draw[newgreen!75, rounded corners=5pt, fill=newgreenfill, fill opacity=0.35] (8.35, 0.15) rectangle (15.15, 4.35);
  \node[font=\sffamily\bfseries\scriptsize, text=newgreen!85!black, align=center] at (11.75, 3.92)
    {Collapsed scheme $W$ on $4$ points\\[-1pt] ($\len(W) = 4k$, \textbf{$3$-regular})};
  \draw[line width=1.4pt, accentblue] (8.85, 1.60) -- (13.75, 1.60);
  \draw[line width=1.1pt, dashed, accentblue!55] (13.75, 1.60) -- (14.65, 1.60);
  \foreach \x/\lbl in {9.45/p_1, 10.75/p_2, 12.05/p_3, 13.35/p_4}{
    \fill[newgreenfill, fill opacity=0.85, draw=newgreen, line width=0.95pt] (\x, 2.46) ellipse (0.42cm and 0.76cm);
    \fill[newgreen] (\x, 1.60) circle (2.8pt);
    \node[below=2pt, font=\sffamily\scriptsize\bfseries, text=newgreen!85!black] at (\x, 1.55) {$\lbl$};
  }
  \draw[opengrey, dashed, fill=white] (14.25, 1.60) circle (2.4pt);
  \node[below=2pt, font=\sffamily\scriptsize, text=opengrey] at (14.25, 1.55) {$\times$};
  \node[font=\sffamily\scriptsize, text=black!82, align=center] at (11.75, 0.66)
    {Each $\widetilde{Z}_r$ absorbs $1$ line per $s \ge 5$ ($\len = k$);\\ total $\len(W) = 4k$, $\HF_W(3) = 4k$ ($3$-regular).};
\end{tikzpicture}
\caption{Geometric mechanism of Theorem~\ref{thm:m2} at $m = 2$, $d = 3$. Every extra $2$-dimensional block $L_s(U_{s,1}^2+U_{s,2}^2)$ ($s \ge 5$) decomposes via Lagrange interpolation into four rank-$1$ quadrics supported on $\{p_1,p_2,p_3,p_4\}$, increasing each of the four local lengths by~$1$ per absorbed block (net cost $+4$, matching $\len(Z_s)=4$) while dropping the support size to~$4$ and restoring $3$-regularity.}
\label{fig:m2-collapse}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:m2}]
Fix $k \ge 5$ and $F_{k,2}^{(3)} = \sum_{r=1}^k L_r(U_{r,1}^2 + U_{r,2}^2)$. We show that any single block $L_s(U_{s,1}^2 + U_{s,2}^2)$ ($5 \le s \le k$) can be expressed as a sum $\sum_{r=1}^4 L_r \cdot \alpha_{s,r}\ell_{s,r}(U_s)^2$ of four rank-$1$ quadrics supported on $\{p_1,p_2,p_3,p_4\}$:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item Choose $M \in P$ complementary to $L_s$, and write $L_r = c_r L_s + d_r M$ for $r = 1,2,3,4$. Because $L_1,L_2,L_3,L_4,L_s$ are pairwise non-proportional, $d_r \neq 0$ for all~$r$ and the ratios $w_r := c_r/d_r \in \kk$ are pairwise distinct.
  \item Since $\kk = \overline{\kk}$, choose four pairwise distinct square roots $t_r := w_r^{1/2}$ ($r = 1,2,3,4$; distinctness of $t_r^2 = w_r$ implies distinctness of $t_r$), set $v_r := (1, t_r)^T \in \kk^2$, and define $\lambda_r := \prod_{j \neq r}(t_r - t_j)^{-1} \in \kk^\times$.
  \item By Lagrange interpolation (Euler's vanishing identities for the Vandermonde determinant), $\sum_{r=1}^4 \lambda_r t_r^p = 0$ for $p \in \{0,1,2\}$ and $\sum_{r=1}^4 \lambda_r t_r^3 = 1$. Defining the rank-$1$ symmetric matrices $A_r := \frac{\lambda_r}{d_r} v_r v_r^T$ ($r = 1,2,3,4$), we obtain
  \[
    \sum_{r=1}^4 d_r A_r = \sum_{r=1}^4 \lambda_r \begin{pmatrix} 1 & t_r \\ t_r & t_r^2 \end{pmatrix} = \mathbf{0}, \qquad
    \sum_{r=1}^4 c_r A_r = \sum_{r=1}^4 \lambda_r \begin{pmatrix} t_r^2 & t_r^3 \\ t_r^3 & t_r^4 \end{pmatrix} = \begin{pmatrix} 0 & 1 \\ 1 & \sum_{r=1}^4 t_r \end{pmatrix} =: Q_0.
  \]
  \item Since $\det(Q_0) = -1 \neq 0$ and $\kk = \overline{\kk}$, choose $P_0 \in \GL_2(\kk)$ with $P_0^T Q_0 P_0 = I_2$, and set $\ell_{s,r}(U_s) := (P_0^T v_r)^T (U_{s,1}, U_{s,2})^T \in U_s$. Then
  \[
    \sum_{r=1}^4 L_r \cdot \frac{\lambda_r}{d_r}\,\ell_{s,r}(U_s)^2 = L_s(U_{s,1}^2 + U_{s,2}^2).
  \]
  \item Repeating for every $s = 5,\dots,k$ (writing $\lambda_{s,r}, d_{s,r}$ to record the $s$-dependence) rewrites $F_{k,2}^{(3)} = \sum_{r=1}^4 L_r \widetilde{Q}_r$, where
  \[
    \widetilde{Q}_r := U_{r,1}^2 + U_{r,2}^2 + \sum_{s=5}^k \frac{\lambda_{s,r}}{d_{s,r}}\,\ell_{s,r}(U_s)^2 \in \Sym^2\!\Bigl(U_r \oplus \bigoplus_{s=5}^k \kk\,\ell_{s,r}(U_s)\Bigr)
  \]
  is a nondegenerate quadratic form in $m_r := 2 + (k-4) = k-2$ independent linear forms.
  \item Letting $\widetilde{Z}_r$ ($r = 1,2,3,4$) be the local Gorenstein scheme at $p_r$ apolar to $L_r \widetilde{Q}_r$ (constructed as in~\eqref{eq:IZr} on the $m_r$ independent linear forms of $\widetilde{Q}_r$), we have $\len(\widetilde{Z}_r) = m_r + 2 = k$, so $W := \bigsqcup_{r=1}^4 \widetilde{Z}_r$ is apolar to $F_{k,2}^{(3)}$ with exact length $\len(W) = 4k = k(2+2)$.
  \item Finally, verify $3$-regularity of $W$: for each $r \in \{1,2,3,4\}$, $I(\widetilde{Z}_r)_3^\perp$ has basis $L_r^3$, $L_r^2 U_{r,1}, L_r^2 U_{r,2}$, $\{L_r^2 \ell_{s,r}(U_s)\}_{s=5}^k$, and $L_r \widetilde{Q}_r$. In $\sum_{r=1}^4 I(\widetilde{Z}_r)_3^\perp$:
  \begin{itemize}[leftmargin=1.4em, itemsep=1pt]
    \item the $4$ forms $L_1^3, L_2^3, L_3^3, L_4^3 \in \Sym^3(P)$ are linearly independent (Vandermonde on $4$ distinct points in degree~$3$);
    \item the $8$ forms $\{L_r^2 U_{r,i}\}_{1 \le r \le 4,\, i \in \{1,2\}}$ lie in pairwise disjoint blocks $U_1,\dots,U_4$;
    \item for each $s \in \{5,\dots,k\}$, the $4$ forms $\{L_r^2 \ell_{s,r}(U_s)\}_{r=1}^4 \subset \Sym^2(P) \otimes U_s$ are linearly independent: in the basis $(M^2, 2L_s M, L_s^2)$ of $\Sym^2(P)$ and the basis $(e_1,e_2)^T := P_0(U_{s,1}, U_{s,2})^T$ of $U_s$, dividing by $d_{s,r}^2 \neq 0$ sends $L_r^2 \ell_{s,r}(U_s)$ to $(1, t_{s,r}^2, t_{s,r}^4) \otimes (1, t_{s,r}) = (1, t_{s,r}, t_{s,r}^2, t_{s,r}^3, t_{s,r}^4, t_{s,r}^5) \in \kk^6$, whose leading $4 \times 4$ Vandermonde block has determinant $\prod_{1 \le i < j \le 4}(t_{s,j} - t_{s,i}) \neq 0$;
    \item the $4$ forms $\{L_r \widetilde{Q}_r\}_{r=1}^4$ have bidegree $(1,2)$ and their $U_r$-blocks $L_r(U_{r,1}^2 + U_{r,2}^2)$ are pairwise disjoint, hence linearly independent.
  \end{itemize}
  Summing dimensions across bidegrees $(3,0)$, $(2,1)$, $(1,2)$ gives
  \[
    \HF_W(3) = 4 + 8 + 4(k-4) + 4 = 4k = \len(W),
  \]
  proving that $W$ is $3$-regular. \qedhere
\end{enumerate}
\end{proof}

\section{Discussion}\label{sec:discussion}

\paragraph{Algorithmic implications.}
Theorem~\ref{thm:main} shows that no degree-only truncation cutoff exists for general symbolic cactus-decomposition algorithms in any degree $d \ge 3$: even for forms whose minimal apolar schemes have local socle degree~$2$ (the very first local Gorenstein type beyond tangential $2$-jets), the required truncation degree $\reg(W)$ grows linearly in the number of collinear components $k$ and thus without bound in the number of variables. In \cite[Remark~5.11]{BOT24}, Bernardi, Oneto, and Taufer had observed that a positive answer to Question~1 (or Question~2) would allow symbolic routines such as \cite[Algorithm~3]{BT20} to restrict basis searches to degrees bounded solely by $d$, mirroring Waring and minimal tangential decompositions. Our negative resolution directly impacts the ongoing computational program on GADs, local cactus rank, and border apolarity pursued in recent works \cite{BRF25,BMT25,BB26,RFT26,BJRF26}, showing that degree bounds for general cactus-decomposition algorithms must incorporate either the number of variables or structural restrictions on the local components.

\paragraph{Distinction from irredundant schemes and historical context.}
Theorem~\ref{thm:main} settles the substantially harder \emph{length-minimal} regularity problem---Bernardi--Oneto--Taufer \cite[\S6, Questions~1 and~2]{BOT24} together with Gesmundo's AGATES \cite[\S1.2, Problem~4 and the first question of Problem~6]{Ges23}---by determining the exact cactus rank $\crank(F_{k,m}^{(d)}) = k(m+2)$, classifying every minimal apolar scheme into $k$ collinear local Gorenstein $(1,m,1)$ components, and proving universal non-$d$-regularity and unbounded regularity across all degrees $d \ge 3$. By contrast, earlier counterexamples addressed only the weaker condition of \emph{irredundancy} (inclusion-minimality without length minimality): in \cite{BOT24}, Bernardi, Oneto, and Taufer constructed irredundant non-$d$-regular schemes (\cite[Examples~5.8 and~5.10]{BOT24}, correcting an earlier extended abstract \cite{BOT21} that had claimed $d$-regularity by treating distributions at distinct points as independent in fixed degree~$d$, a truncation obstruction already visible for $d+2$ collinear points) and explicitly posed Questions~1 and~2 as open for length-minimal cactus schemes. Likewise, in Gesmundo's AGATES list \cite[\S1.2]{Ges23}, Problem~5 concerns irredundant apolar schemes---for which a recent preprint~\cite{snt26} constructs irredundant schemes of unbounded regularity without establishing cactus-rank minimality.

\paragraph{Minimal thresholds and natural open conjectures.}
Theorem~\ref{thm:main} certifies universal non-$d$-regularity unconditionally for $m > k^3 + 11k^2 + 12k$; at $d = 3$, $k = 5$, $m = 461$, this yields $\crank(F_{5,461}^{(3)}) = 2315$ with $\reg(W) \ge 4$ for every minimal apolar scheme $W$ (attained with equality by $\reg(Z) = 4$). Combining this with \cite[Proposition~5.12]{BOT24} (which proves $3$-regularity for all irredundant cubic apolar schemes of length at most~$7$) pins the smallest cactus rank of a cubic form admitting a non-$3$-regular minimal apolar scheme inside the interval $[8, 2315]$ (Figure~\ref{fig:thresholds}(B)). Meanwhile, Theorem~\ref{thm:m2} shows that $m = 2$ collapses onto $4$ collinear points at $d = 3$, whereas already at $m = 3$ a single block $L_s \sum_{i=1}^3 U_{s,i}^2$ requires local length $5$ rather than $4$ and resists the $4$-point rank-$1$ fold. Motivated by this $m = 2$ versus $m = 3$ transition and by the explicit $17$-variable cubic $F_{5,3}^{(3)}$ (whose natural scheme $Z$ has length $25$ and $\HF_Z(3) = 24 < 25$), we suspect the polynomial threshold in $k$ is purely an artifact of our global surplus bound:

\begin{conjecture}[Sharp Block-Rank Threshold $m = 3$]\label{conj:m3}
For every $d \ge 3$, every $k \ge d+2$, and every $m \ge 3$, the form $F_{k,m}^{(d)}$ has exact cactus rank $k(m+2)$, and every minimal apolar scheme $W$ of $F_{k,m}^{(d)}$ is supported on $S = \{p_1,\dots,p_k\}$ (hence satisfies $\reg(W) \ge k-1 > d$). In particular, the $17$-variable cubic $F_{5,3}^{(3)}$ has $\crank(F_{5,3}^{(3)}) = 25$ and every minimal apolar scheme of $F_{5,3}^{(3)}$ has regularity at least~$4$ (with $\reg(Z) = 4$).
\end{conjecture}

\begin{problem}[Minimal Irregular Cubic Cactus Rank]\label{prob:mincr}
Determine the exact smallest integer $r_{\min} \in [8, 2315]$ for which there exists a cubic form $F \in \calS_3$ with $\crank(F) = r_{\min}$ admitting a minimal apolar scheme $W$ with $\reg(W) \ge 4$.
\end{problem}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\appendix
\section{Why Exact Degree-\texorpdfstring{$\le 3$}{<= 3} Artinian Duality Is Essential When \texorpdfstring{$\frakm_q^4 \neq 0$}{m\_q\textasciicircum 4 != 0}}\label{app:truncation}

A tempting shortcut when analyzing a local $0$-dimensional scheme $W_q \subset \PP(V)$ apolar to a cubic $F_q \in I(W_q)_3^\perp$ is to assume that its dehomogenization $\tilde{f}_q \in \kk[H_q]_{\le 3}$ is annihilated by the \emph{entire} affine ideal $J_q$, which would imply $\len(W_q) \ge \dim\Inv(\tilde{f}_q)$ (where $\Inv(\tilde{f}_q)$ denotes the Macaulay inverse system generated by all partial derivatives of $\tilde{f}_q$). For local schemes with $\frakm_q^4 \neq 0$, this assumption is false: $F_q \in I(W_q)_3^\perp$ implies only that $\tilde{f}_q$ is the degree-$\le 3$ truncation of some higher-degree polynomial $\widehat{f}_q \in J_q^\perp$, and $\len(W_q)$ can be strictly smaller than $\dim\Inv(\tilde{f}_q)$. We record two explicit examples illustrating why Section~\ref{sec:core} works strictly via degree-$\le 3$ evaluations of~\eqref{eq:duality}.

\begin{example}[Curvilinear $7$-Jet]\label{ex:7jet}
Work in $\PP^3$ with homogeneous coordinates $(X_0, Y, U_1, U_2)$ and dual coordinates $(y_0, y_Y, y_{U_1}, y_{U_2})$, supported at $q = [X_0]$. Define the curvilinear $7$-jet $A_q := \kk[z]/(z^7)$ ($\len(W_q) = 7$, $\frakm_q^6 \neq 0$) via the surjection $\kk[y_Y, y_{U_1}, y_{U_2}] \twoheadrightarrow \kk[z]/(z^7)$ sending
\[
  y_Y \mapsto z^2, \qquad y_{U_1} \mapsto z, \qquad y_{U_2} \mapsto z^3,
\]
with kernel $J_q = (y_Y - y_{U_1}^2,\; y_{U_2} - y_{U_1}^3,\; y_{U_1}^7)$, and define the linear functional $\Lambda_q \in A_q^*$ by $\Lambda_q(z^6) = 1$ and $\Lambda_q(z^j) = 0$ for $0 \le j \le 5$. Evaluating $\Lambda_q$ on all $20$ monomials of degree $\le 3$ in $(y_Y, y_{U_1}, y_{U_2})$ gives nonzero values solely on
\[
  \Lambda_q(y_{U_2}^2) = \Lambda_q(z^6) = 1, \qquad
  \Lambda_q(y_Y y_{U_1} y_{U_2}) = \Lambda_q(z^6) = 1, \qquad
  \Lambda_q(y_Y^3) = \Lambda_q(z^6) = 1.
\]
Hence by~\eqref{eq:duality}, $W_q$ is apolar to the homogeneous cubic
\[
  F_q = \tfrac{1}{2} X_0 U_2^2 + Y U_1 U_2 + \tfrac{1}{6} Y^3,
\]
whose divided-power dehomogenization $\tilde{f}_q = \frac{1}{2} U_2^2 + Y U_1 U_2 + \frac{1}{6} Y^3$ has partial derivatives $y_Y \circ \tilde{f}_q = U_1 U_2 + \frac{1}{2} Y^2$, $y_{U_1} \circ \tilde{f}_q = Y U_2$, $y_{U_2} \circ \tilde{f}_q = U_2 + Y U_1$, $y_Y^2 \circ \tilde{f}_q = Y$, $y_Y y_{U_1} \circ \tilde{f}_q = U_2$, $y_Y y_{U_2} \circ \tilde{f}_q = U_1$, and $y_Y^3 \circ \tilde{f}_q = 1$. Hence the Macaulay inverse system $\Inv(\tilde{f}_q)$ is spanned by the $8$ linearly independent polynomials
\[
  \Inv(\tilde{f}_q) = \Span_{\kk}\bigl\{1,\; Y,\; U_1,\; U_2,\; Y U_2,\; U_2 + Y U_1,\; U_1 U_2 + \tfrac{1}{2} Y^2,\; \tilde{f}_q\bigr\}.
\]
Thus $\len(W_q) = 7 < 8 = \dim\Inv(\tilde{f}_q)$: the relation $y_Y - y_{U_1}^2 \in J_q$ fails to annihilate $\tilde{f}_q$ (since $(y_Y - y_{U_1}^2) \circ \tilde{f}_q = U_1 U_2 + \frac{1}{2} Y^2 \neq 0$), even though its degree-$3$ homogenization $y_0(y_0 y_Y - y_{U_1}^2)$ annihilates $F_q$ because $\Lambda_q(z^2 - z^2) = 0$.
\end{example}

\begin{example}[Jordan-Block Family]\label{ex:jordan}
For any integer $r \ge 1$, consider the polynomial
\[
  \widehat{f}_r := \sum_{i=1}^r \Bigl(x_i z_i + \tfrac{1}{2} y_i^2 + M y_i z_i + \tfrac{1}{4} M^2 z_i^2\Bigr) \in \kk[M, x_1,\dots,x_r, y_1,\dots,y_r, z_1,\dots,z_r]_{\le 4}.
\]
Differentiating $\widehat{f}_r$ gives $\partial_{x_i}\widehat{f}_r = z_i$, $\partial_{y_i}\widehat{f}_r = y_i + M z_i$, $\partial_{z_i}\widehat{f}_r = x_i + M y_i + \frac{1}{2} M^2 z_i$, $\partial_M\widehat{f}_r = \sum_i(y_i z_i + \frac{1}{2} M z_i^2)$, $\partial_M^2\widehat{f}_r = \frac{1}{2}\sum_i z_i^2$, $\partial_M \partial_{y_i}\widehat{f}_r = z_i$, $\partial_M \partial_{z_i}\widehat{f}_r = y_i + M z_i$, $\partial_{y_i}\partial_{z_i}\widehat{f}_r = M$, $\partial_{z_i}^2 \widehat{f}_r = \frac{1}{2} M^2$, and $\partial_{y_i}^2 \widehat{f}_r = 1$. Together with $\widehat{f}_r$, these span the inverse system $\Inv(\widehat{f}_r)$ of exact dimension $3r + 6$ (with basis $1$, $M$, $M^2$, $\{z_i\}_{i=1}^r$, $\{y_i + M z_i\}_{i=1}^r$, $\{x_i + M y_i + \frac{1}{2} M^2 z_i\}_{i=1}^r$, $\sum_i z_i^2$, $\sum_i(y_i z_i + \frac{1}{2} M z_i^2)$, $\widehat{f}_r$), so the local Artinian Gorenstein algebra $A_q := \kk[\partial_M, \partial_x, \partial_y, \partial_z]/\Ann(\widehat{f}_r)$ has exact length $3r + 6$. Let $U := \Span_{\kk}\{x_1,\dots,x_r, y_1,\dots,y_r, z_1,\dots,z_r\}$. The degree-$\le 3$ truncation $\tilde{f}_r := \sum_{i=1}^r (x_i z_i + \frac{1}{2} y_i^2 + M y_i z_i)$ defines a homogeneous cubic $F_q$ apolar to $W_q = \operatorname{Spec}(A_q)$ whose $M$-coefficient quadratic form $B_q := H_U(F_q)(y_M) = 2\sum_{i=1}^r y_i z_i$ has rank $2r$ (so $\len(W_q) = 3r + 6 < 4r + 2 = 2 + 2\rank(B_q)$ for all $r \ge 5$). Yet its inverse system $\Inv(\tilde{f}_r)$ has basis $\{1, M\} \cup \{z_i, y_i, M z_i, x_i + M y_i\}_{i=1}^r \cup \{\sum_i y_i z_i, \tilde{f}_r\}$ of exact dimension $4r + 4 > 3r + 6$ for every $r \ge 3$ (for example, at $r = 6$, $\len(W_q) = 24 < 28 = \dim\Inv(\tilde{f}_6)$). Thus naive truncation-inverse-system length bounds fail arbitrarily badly as $r \to \infty$, whereas exact degree-$\le 3$ duality~\eqref{eq:duality} holds identically.
\end{example}


\begin{thebibliography}{99}

\bibitem{BMT25}
E.~Barrilli, B.~Mourrain, and D.~Taufer,
\emph{Generalized additive decompositions of symmetric tensors},
arXiv preprint (2025), \url{https://arxiv.org/abs/2510.25681}

\bibitem{BJMR18}
A.~Bernardi, J.~Jelisiejew, P.~Macias~Marques, and K.~Ranestad,
\emph{On polynomials with given Hilbert function and applications},
Collect.\ Math.\ \textbf{69} (2018), no.~1, 39--64.

\bibitem{BJRF26}
A.~Bernardi, J.~Jelisiejew, and O.~Reig~Fit\'e,
\emph{Hankel and multiplication tensor completions for cactus rank},
arXiv preprint (2026), \url{https://arxiv.org/abs/2606.30600}

\bibitem{BOT21}
A.~Bernardi, A.~Oneto, and D.~Taufer,
\emph{On the regularity of cactus schemes},
Extended abstract, MEGA 2021 (Effective Methods in Algebraic Geometry, Troms\o, Norway, June 7--11, 2021).

\bibitem{BOT24}
A.~Bernardi, A.~Oneto, and D.~Taufer,
\emph{On schemes evinced by generalized additive decompositions and their regularity},
J.\ Math.\ Pures Appl.\ \textbf{188} (2024), 446--469,\\
\url{https://doi.org/10.1016/j.matpur.2024.06.007}\\
and \url{https://arxiv.org/abs/2309.12961}

\bibitem{BR13}
A.~Bernardi and K.~Ranestad,
\emph{On the cactus rank of cubic forms},
J.\ Symbolic Comput.\ \textbf{50} (2013), 291--297.

\bibitem{BRF25}
A.~Bernardi and O.~Reig~Fit\'e,
\emph{A refinement on the local cactus rank algorithm},
arXiv preprint (2025), \url{https://arxiv.org/abs/2508.15062}

\bibitem{BT20}
A.~Bernardi and D.~Taufer,
\emph{Waring, tangential and cactus decompositions},
J.\ Math.\ Pures Appl.\ \textbf{143} (2020), 1--30,
\url{https://doi.org/10.1016/j.matpur.2020.07.003}

\bibitem{BB14}
W.~Buczy\'nska and J.~Buczy\'nski,
\emph{Secant varieties to high degree Veronese reembeddings, catalecticant matrices and smoothable Gorenstein schemes},
J.\ Algebraic Geom.\ \textbf{23} (2014), 63--90.

\bibitem{BB26}
W.~Buczy\'nska and J.~Buczy\'nski,
\emph{Apolarity for border cactus decompositions},
arXiv preprint (2026), \url{https://arxiv.org/abs/2601.19558}

\bibitem{Ges23}
F.~Gesmundo,
\emph{Geometry of tensors: Open problems and research directions},
AGATES problem list, arXiv preprint (2023), \url{https://arxiv.org/abs/2304.10570}

\bibitem{IK99}
A.~Iarrobino and V.~Kanev,
\emph{Power Sums, Gorenstein Algebras, and Determinantal Loci},
Lecture Notes in Mathematics, vol.~1721, Springer, Berlin, 1999.

\bibitem{Lan12}
J.~M.~Landsberg,
\emph{Tensors: Geometry and Applications},
Graduate Studies in Mathematics, vol.~128, American Mathematical Society, Providence, RI, 2012.

\bibitem{RFT26}
O.~Reig~Fit\'e and D.~Taufer,
\emph{Determinantal computation of minimal local GADs},
arXiv preprint (2026), \url{https://arxiv.org/abs/2603.08836}

\bibitem{snt26}
sntntHb,
\emph{Unbounded regularity of irredundant apolar schemes: Complete resolution of ARXP-30028 Problem~5},
Zenodo preprint (December~3, 2026),\\
\url{https://doi.org/10.5281/zenodo.24776977}

\end{thebibliography}
\end{document}